\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Convergence of lattice nesting fields to the CLE nesting field: critical percolation and the critical random-cluster model},pdfauthor={Yan Ru Pei},pdfkeywords={conformal loop ensemble, nesting field, critical percolation, random-cluster model, scaling limit, Camia-Newman construction}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{hypothesisH}{Hypothesis (H)}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Dd}{\mathbb D}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\SLE}{\mathrm{SLE}}
\newcommand{\calL}{\mathcal L}
\newcommand{\calT}{\mathcal T}
\newcommand{\calC}{\mathcal C}
\newcommand{\calF}{\mathcal F}
\newcommand{\calS}{\mathcal S}
\newcommand{\surr}{\mathrel{\mathrm{surr}}}
\newcommand{\FK}{\phi}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Convergence of lattice nesting fields to the CLE nesting field:\\critical percolation and the critical random-cluster model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Miller, Watson and Wilson constructed the weighted nesting field of the conformal loop ensemble \(\CLE_\kappa\): each loop carries an independent random weight, and the field at a point is the sum of the weights of the loops surrounding it, suitably centred. They asked whether the nesting fields of discrete loop models that converge to CLE converge to this field. We prove that they do for critical site percolation on the triangular lattice in the unit disc. With independent identically distributed weights of finite variance, the centred lattice nesting field converges in law to the nesting field of \(\CLE_6\), jointly against bounded compactly supported test functions and in the local Sobolev space \(H^{-1-\nu}_{\mathrm{loc}}\) for every \(\nu>0\). For the critical random-cluster model on \(\Z^2\) with cluster weight \(1\le q<4\) we prove the whole-plane analogue, conditional on the convergence of the complete random-cluster loop collection to nested whole-plane \(\CLE_{\kappa}\) stated in a recent preprint. Tested against mean-zero functions, the lattice field needs no centring, and its limit is the ball-regularised nesting field of whole-plane \(\CLE_\kappa\); we identify this limit with the limit of Miller--Watson--Wilson fields on growing domains, for weights of any mean. The proofs rest on a variance bound that is uniform in the mesh. We obtain it by tiling each dyadic band of loop diameters at its own scale, using the ratio-mixing property of Duminil-Copin and Manolescu for the random-cluster model and independence for percolation. A lattice version of the ball cut-off then matches the lattice field with Miller, Watson and Wilson's own regularisation. For percolation we derive loop-by-loop convergence from the full scaling limit construction of Camia and Newman, including excursions that come within one hexagon of the boundary of their domain.
\end{abstract}
\section{Introduction}\label{sec:intro}

\subsection{Nesting fields}

The conformal loop ensemble \(\CLE_\kappa\), \(\kappa\in(8/3,8)\), is a random countable collection of loops in a planar domain \cite{She09}. Each point of the domain is surrounded by infinitely many loops, and the number of loops surrounding a ball of radius \(\eps\) around \(z\) grows like a constant times \(\log(1/\eps)\) \cite{SSW09}. Miller, Watson and Wilson \cite{MWW15} attach to each loop \(L\) an independent weight \(\xi_L\) with law \(\mu\) and consider
\[
 S_z(\eps)=\sum_{L\text{ surrounds }B(z,\eps)}\xi_L,\qquad h_\eps(z)=S_z(\eps)-\E S_z(\eps).
\]
They prove that \(h_\eps\) converges, as \(\eps\to0\), to a random distribution \(h\), the \emph{weighted nesting field} of the CLE, which lies in \(H^{-2-\nu}_{\mathrm{loc}}\) for every \(\nu>0\) and is a conformally invariant function of the loops and the weights \cite[Theorem~1.1]{MWW15}. When \(\kappa=4\) and \(\mu\) is a suitable symmetric two-point law, \(h\) is a Gaussian free field \cite{MWW15}.

Many lattice loop models converge to CLE. For critical site percolation on the triangular lattice the cluster boundaries converge to \(\CLE_6\) \cite{Smi01,CN06,CN07}. For the critical random-cluster (FK) model the convergence of the full loop ensemble in domains was proved for \(q=2\) by Kemppainen and Smirnov \cite{KS}, and the convergence of the complete collection of interfaces to nested whole-plane \(\CLE_{\kappa(q)}\) for \(1\le q<4\) is stated in the preprint \cite{OAI223a}. Each such model has a lattice nesting field: the sum of the weights of the lattice loops surrounding a point. Miller, Watson and Wilson ask \cite[p.~33, Question~5]{MWW15} whether the nesting fields of these discrete models converge to the nesting field of CLE.

This does not follow from the convergence of the loops. Near a point there are of order \(\log(1/\delta)\) lattice loops at all scales between the mesh \(\delta\) and the macroscopic scale, and loop convergence controls only finitely many loops above any fixed size. What is needed is a bound on the small-loop part of the field that is uniform in the mesh. We prove such a bound and answer the question for critical percolation on the triangular lattice in the disc, unconditionally, and for the critical random-cluster model on \(\Z^2\) with \(1\le q<4\) in the whole plane, conditionally on the convergence of its complete loop collection as stated in \cite{OAI223a}.

\subsection{Critical percolation}

Let \(\delta T\) be the triangular lattice of mesh \(\delta\), whose sites we identify with the hexagons of the dual hexagonal lattice \(\delta H\). Let \(\Dd\) be the unit disc and \(\Dd^\delta\) its \(\delta\)-approximation, the largest Jordan set of hexagons contained in \(\Dd\) \cite[Definition~4.1]{CN06}. Colour each hexagon of \(\Dd^\delta\) blue or yellow independently with probability \(1/2\), and colour every hexagon outside \(\Dd^\delta\) blue (monochromatic boundary condition). Let \(L_\delta\) be the set of \emph{cluster-boundary loops}: the simple loops on the edges of \(\delta H\) that separate blue hexagons from yellow ones. Every such loop runs inside the closure of \(\Dd^\delta\). For a loop \(\ell\) write
\[
 \Int\ell=\{z\in\C\setminus\ell:\ind(\ell,z)\neq0\},
\]
where \(\ind\) is the winding number. For lattice loops this is the Jordan interior. The loops surrounding a point are those with the point in their interior (Section~\ref{sec:conventions}).

\begin{theorem}[Percolation]\label{thm:perc}
Let \((\xi_\ell)_{\ell\in L_\delta}\) be independent with law \(\mu\), \(\int x^2\dd\mu<\infty\), independent of the percolation. Put
\[
 h_\delta(z)=\sum_{\ell\in L_\delta}\xi_\ell\one_{\Int\ell}(z),\qquad \bar h_\delta=h_\delta-\E h_\delta,
\]
a finite sum, and let \(h\) be the weighted nesting field of \(\CLE_6\) in \(\Dd\) with weight law \(\mu\) \cite[Theorem~1.1]{MWW15}. Then for all \(f_1,\dots,f_k\in L^\infty(\Dd)\) with compact support in \(\Dd\),
\[
 \bigl(\langle\bar h_\delta,f_i\rangle\bigr)_{i\le k}\longrightarrow\bigl(\langle h,f_i\rangle\bigr)_{i\le k}\quad\text{in law as }\delta\to0.
\]
Moreover \(\bar h_\delta\to h\) in law in \(H^{-1-\nu}_{\mathrm{loc}}(\Dd)\) for every \(\nu>0\); in particular \(h\in H^{-1-\nu}_{\mathrm{loc}}(\Dd)\) almost surely.
\end{theorem}

For \(f\in C_c^\infty(\Dd)\) the pairing \(\langle h,f\rangle\) is that of \cite[Theorem~1.1]{MWW15}. For bounded compactly supported \(f\) we define \(\langle h,f\rangle\) as the \(L^2\) limit of \(\langle h_\eps,f\rangle\) as \(\eps\to0\), which exists by \cite[Theorem~4.1]{MWW15} (see Section~\ref{sec:perc-proof}). Theorem~\ref{thm:perc} is unconditional. It rests on the full scaling limit construction of Camia and Newman \cite{CN06}, which we use as printed, together with the steps of its proof listed in Section~\ref{sec:loops}.

\subsection{The critical random-cluster model}

Let \(1\le q<4\) and \(\kappa=\kappa(q)=4\pi/\arccos(-\sqrt q/2)\in(4,6]\). Let \(\FK_\delta\) be the critical random-cluster measure on \(\delta\Z^2\) with cluster weight \(q\), the unique infinite-volume measure at the self-dual point \cite{BDC12,DST17}, and let \(L_\delta\) be the collection of its medial loops, the interfaces between primal and dual clusters, drawn straight along the medial edges and passing twice through a medial vertex where the loop bounces (as in \cite[Section~2]{Pei26}). All loops are finite almost surely. Let \(\Gamma\) be nested whole-plane \(\CLE_\kappa\) \cite[Appendix~A]{MWW15}.

\begin{hypothesisH}
For \(1\le q<4\), the loop collections \(L_\delta\) converge in law to \(\Gamma\) as \(\delta\to0\), in the spherical matching topology of \cite[Section~1.2]{OAI223a}.
\end{hypothesisH}

This is the statement of \cite[Theorem~1.1(ii)]{OAI223a}. The matching topology is metrised by a separable metric \cite[Lemma~B.1]{Pei26}, and the drawing convention does not affect the limit \cite[Lemma~B.3]{Pei26}. For \(q=2\), Kemppainen and Smirnov proved the convergence of the full FK-Ising loop ensemble in domains in a Hausdorff-type topology \cite[Theorem~1.1]{KS}; that is not the matching topology we use.

Write \(\calT_0\) for the set of \(f\in L^\infty(\C)\) with compact support and \(\int f=0\). The test functions have mean zero because the whole-plane field is defined only modulo additive constants: every point is surrounded by infinitely many loops.

\begin{theorem}[Random-cluster model]\label{thm:fk}
Let \(1\le q<4\) and let \((\xi_\ell)\) be independent with law \(\mu\), \(\int x^2\dd\mu<\infty\), independent of the loops; put \(m=\int x\dd\mu\). For \(f\in\calT_0\) the sum
\[
 \langle h_\delta,f\rangle=\sum_{\ell\in L_\delta}\xi_\ell\int_{\Int\ell}f
\]
has almost surely finitely many nonzero terms, is square integrable and has mean zero. Now assume Hypothesis~(H). Let \((\xi_\gamma)_{\gamma\in\Gamma}\) be independent with law \(\mu\), and for \(\eps>0\) put
\[
 \langle S^\eps,f\rangle=\sum_{\gamma\in\Gamma}\xi_\gamma\int f(z)\one\{\gamma\surr\bar B(z,\eps)\}\dd z,
\]
where \(\gamma\surr\bar B(z,\eps)\) means that \(\gamma\cap\bar B(z,\eps)=\varnothing\) and \(\ind(\gamma,z)\neq0\). This sum has almost surely finitely many nonzero terms and mean zero, the limit \(\langle h^\C,f\rangle=\lim_{\eps\to0}\langle S^\eps,f\rangle\) exists in \(L^2\), and for all \(f_1,\dots,f_k\in\calT_0\),
\[
 \bigl(\langle h_\delta,f_i\rangle\bigr)_{i\le k}\longrightarrow\bigl(\langle h^\C,f_i\rangle\bigr)_{i\le k}\quad\text{in law as }\delta\to0.
\]
\end{theorem}

The first sentence of the theorem is unconditional. The field \(h^\C\) is the regularisation of \cite{MWW15} applied to whole-plane \(\CLE_\kappa\); the construction of \cite{MWW15} itself is for proper domains. No centring is needed: for mean-zero test functions the lattice field and the ball-regularised continuum field have mean zero exactly (Lemmas~\ref{lem:fk-finite} and~\ref{lem:E}). The continuum statements use Hypothesis~(H) for the convergence and also to transfer finiteness of expected loop counts and mesh-uniform bounds from the lattice. The remaining statements are conditional in the same way.

\begin{corollary}[Diameter regularisation]\label{cor:diam}
Assume Hypothesis~(H). For \(f\in\calT_0\), almost surely
\[
 \langle h^\C,f\rangle=\lim_{\eta\to0}\sum_{\gamma\in\Gamma,\ \diam\gamma\ge\eta}\xi_\gamma\int_{\Int\gamma}f\quad\text{in }L^2.
\]
\end{corollary}

\begin{corollary}[Sobolev convergence modulo constants]\label{cor:sobolev}
Assume Hypothesis~(H). Fix \(\psi_0\in C_c^\infty(\C)\) with \(\int\psi_0=1\), and put \(\langle\tilde h_\delta,g\rangle=\langle h_\delta,g-(\int g)\psi_0\rangle\) and \(\langle\tilde h,g\rangle=\langle h^\C,g-(\int g)\psi_0\rangle\). Then \(\tilde h_\delta\to\tilde h\) in law in \(H^{-1-\nu}_{\mathrm{loc}}(\C)\) for every \(\nu>0\).
\end{corollary}

\begin{proposition}[Growing domains]\label{prop:domains}
Assume Hypothesis~(H). Let \(1\le q<4\), \(r>0\), and \(f_1,\dots,f_k\in C_c^\infty(B(0,r/2))\) with \(\int f_i=0\). Let \(D_n\) be proper simply connected domains with \(\dist(0,\partial D_n)\to\infty\), and let \(h^{D_n}\) be the weighted nesting field of \(\CLE_\kappa\) in \(D_n\) with weight law \(\mu\) \cite[Theorem~1.1]{MWW15}. Then \((\langle h^{D_n},f_i\rangle)_i\to(\langle h^\C,f_i\rangle)_i\) in law, for every mean \(m\) of \(\mu\).
\end{proposition}

Proposition~\ref{prop:domains} identifies the limit in Theorem~\ref{thm:fk} with the limit of the fields of \cite{MWW15} on growing domains. It uses the normalisation \(\varphi(0)=0\) of the conformal map in the whole-plane coupling, which comes from the proof of \cite[Theorem~A.1]{MWW15} (Section~\ref{sec:domains}).

\subsection{Ideas of the proofs}\label{sec:ideas}

\emph{A uniform variance bound by per-band tiling (Section~\ref{sec:variance}).} Fix a dyadic band of loop diameters \([\sigma/2,\sigma)\). A loop of this band whose interior contains \(z\) lies in \(B(z,\sigma)\). Tile the plane by squares of side \(\sigma\). The contribution of one tile depends only on the configuration in a ball of radius \(2\sigma\), and it has uniformly bounded moments, since a ball of radius \(2\sigma\) meets only \(O(1)\) loops of diameter at least \(\sigma/2\) (the crossing tail and local counts of \cite[Lemma~A.1, Corollary~A.2]{Pei26}). For the random-cluster model the ratio-mixing property of Duminil-Copin and Manolescu \cite[Proposition~2.9]{DM22} decorrelates distant tiles at a polynomial rate; for percolation distant tiles are independent. Summing over pairs of tiles bounds the variance of the band by \(CR^4(\sigma/R)^{c}\) (random-cluster) or \(C\sigma^2\) (percolation), uniformly in the mesh, and Minkowski's inequality over bands bounds the whole small-loop field (Lemmas~\ref{lem:V-fk}--\ref{lem:Vprime}). Mixing is applied one band at a time, where each tile carries \(O(1)\) loops; applying it to the whole small-loop count at once would cost a product of means of order \(\log(\eta/\delta)\). The per-band tiling adapts the one-scale concentration argument for circle measures in our earlier work \cite[Lemma~2.3]{Pei26}.

\emph{The cut-off swap on the lattice (Section~\ref{sec:swap}).} The lattice field differs from its ball-regularised version \(\sum_\ell\xi_\ell\one\{\ell\surr\bar B(z,\eps)\}\) by the loops around \(z\) that meet \(\bar B(z,\eps)\). Small loops of this kind form a field of the type above, and large ones force a one-arm event from scale \(\eps\). The difference therefore has variance \(O(\eps^{c})\) uniformly in the mesh (Lemma~\ref{lem:W}). The limit is identified through the ball regularisation of \cite{MWW15} itself, so no continuum comparison of cut-offs is needed, and \cite[Theorem~4.1]{MWW15} supplies the limit \(\eps\to0\).

\emph{Whole-plane identities (Sections~\ref{sec:fk} and~\ref{sec:domains}).} On the lattice, the expected number of loops of diameter less than \(\eta\) surrounding a point does not depend on the point \cite[Lemma~2.2]{Pei26}, so the lattice field has mean zero against mean-zero test functions. In the continuum, translation and rotation invariance of whole-plane CLE give the same for the ball-regularised field (Lemma~\ref{lem:E}), and scale invariance gives \(\E\#\{\gamma\surr\bar B(u,a),\ \text{not}\ \bar B(u,b)\}=\nu_*\log(b/a)\) (Lemma~\ref{lem:G}). With the whole-plane coupling of \cite[Theorem~A.1]{MWW15} and their Lemmas~2.6 and~2.7, this identifies the whole-plane field with the limit of the fields on growing domains, including weights of nonzero mean.

\emph{Loop-by-loop convergence for percolation (Section~\ref{sec:loops}).} Camia and Newman construct the continuum loops of percolation by iterated \(\SLE_6\) explorations, and they prove that the first \(k\) exploration paths and the boundaries of the domains they create converge jointly \cite[Theorem~5]{CN06}. We need more: the loop formed at a given step converges as a closed curve, and the discrete and continuum constructions agree on which steps form loops. Lemma~\ref{lem:Mprime} proves both from the steps of their proof. Two points need care. First, an excursion of a discrete exploration path may come within one hexagon of the boundary of its domain (a \emph{pinch}), so that the region between the excursion and the boundary splits into several components with mixed boundary condition; the cluster boundary then runs through several of them. We define the loop formed at a step as the cluster boundary that contains the creating excursion, which is the rule of \cite[p.~21]{CN06}, and we show that the other components are small. Second, the three-arm bound near the boundary of a domain created by earlier explorations, which Camia and Newman obtain from six arms \cite[p.~37]{CN06}, needs an additional argument for domains that touch the boundary of the disc; we give it in Lemma~\ref{lem:arms}.

\subsection{Credits and related work}

The nesting field and its ball regularisation are due to Miller, Watson and Wilson \cite{MWW15}, who also constructed whole-plane CLE and its coupling with CLE in large domains \cite[Appendix~A]{MWW15}; Lemma~\ref{lem:G} is a variant, for balls, of the translation-invariance argument in their proof of \cite[Lemma~2.6]{MWW15}. The counting of nested loops goes back to Schramm, Sheffield and Wilson \cite{SSW09}, and the definition of the loops surrounding a point that we use is Sheffield's \cite[Section~4.1]{She09}. The percolation input is the full scaling limit of Camia and Newman \cite{CN06}, which rests on the convergence of the exploration path \cite{Smi01,CN07}; its identification with \(\CLE_6\) is recorded in \cite{SSW09,She09}. The facts about \(\SLE_6\) that we use are from Rohde and Schramm \cite{RS05}. The random-cluster inputs are the ratio-mixing property and the one-arm bound of Duminil-Copin and Manolescu \cite{DM22}, the crossing tail and the exact centering of our earlier paper \cite{Pei26}, and the loop convergence stated in \cite{OAI223a}.

For the double-dimer model, whose loops converge to \(\CLE_4\), Basok and Izyurov proved that the nesting field, with unit weights, converges to the nesting field of \(\CLE_4\) \cite{BI25}; their proof uses the Kasteleyn structure of the dimer model. Duminil-Copin and Lis constructed a nesting field for the double random current \cite{DCL19}. The present arguments use instead spatial decorrelation and arm bounds, which hold for percolation and for the random-cluster model with \(1\le q\le4\).

\subsection{Organisation}

Section~\ref{sec:setting} fixes conventions and collects the inputs. Section~\ref{sec:variance} proves the uniform variance bounds and Section~\ref{sec:swap} the lattice cut-off swap. Section~\ref{sec:loops} proves loop-by-loop convergence for percolation, and Section~\ref{sec:perc-proof} proves Theorem~\ref{thm:perc}. Section~\ref{sec:fk} proves Theorem~\ref{thm:fk} and the two corollaries, and Section~\ref{sec:domains} proves Proposition~\ref{prop:domains}. Section~\ref{sec:remarks} discusses the hypotheses and open cases.

\section{Conventions and inputs}\label{sec:setting}

\subsection{Loops and surrounding}\label{sec:conventions}

A loop is a continuous map of the circle into \(\C\), up to reparametrisation. For a loop \(\ell\) and \(z\notin\ell\), \(\ind(\ell,z)\) is its winding number around \(z\), and
\[
 \Int\ell=\{z\notin\ell:\ind(\ell,z)\ne0\}.
\]
This is Sheffield's definition \cite[Section~4.1, p.~24]{She09}: for a loop in the uniform closure of simple loops the winding number around a point off the loop is \(0\) or \(\pm1\), and the point is \emph{surrounded} in the latter case; \cite[p.~25]{She09} extends this to the loops of CLE. The papers \cite{MWW15,MWW16} use the word without a formal definition. The loops of Camia and Newman are uniform limits of simple lattice loops (Section~\ref{sec:loops}), so this definition applies to them. For lattice loops, which are simple, \(\Int\ell\) is the Jordan interior. For a closed disc we write
\[
 \ell\surr\bar B(z,\eps)\iff \ell\cap\bar B(z,\eps)=\varnothing\ \text{and}\ \ind(\ell,z)\neq0;
\]
then the index is nonzero on all of \(\bar B(z,\eps)\). Miller, Watson and Wilson use open balls. The two relations differ only when \(\dist(z,\ell)=\eps\). For each loop this happens only for \(z\) in a Lebesgue-null set (see the proof of Lemma~\ref{lem:C-perc}), and there are countably many loops, so the fields of \cite[(1.1)--(1.2)]{MWW15}, integrated against test functions, are unchanged.

\begin{lemma}[Elementary facts]\label{lem:elem}
Let \(\ell\) be a bounded loop.
\begin{enumerate}
 \item[(a)] If \(\ell\surr\bar B(z,\eps)\), then \(\diam\ell>2\eps\).
 \item[(b)] If \(z\in\Int\ell\), then \(\Int\ell\) lies in the convex hull of \(\ell\), and \(\ell\subset\bar B(z,\diam\ell)\).
 \item[(c)] If \(\ell\) misses a connected set \(U\), then \(\ind(\ell,\cdot)\) is constant on \(U\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every ray from \(z\) meets \(\ell\), at distance greater than \(\eps\) from \(z\); take two opposite rays. (b) The complement of the convex hull of \(\ell\) is connected and unbounded, so the index vanishes there. For \(p\in\ell\) the convex set \(\bar B(p,\diam\ell)\) contains \(\ell\), hence its convex hull, so \(|z-p|\le\diam\ell\). (c) The index is locally constant off \(\ell\).
\end{proof}

\subsection{Weights}

Throughout, \((\xi_\ell)\) are independent with law \(\mu\), independent of the loops, and \(m=\E\xi\), \(s^2=\Var\xi\), \(M_2=\E\xi^2<\infty\). For a random collection of loops \(\calL\) and coefficients \(a_\ell\) that are functions of \(\calL\), finitely many of them nonzero,
\begin{equation}\label{eq:W}
 \Var\Bigl(\sum_\ell\xi_\ell a_\ell\Bigr)=m^2\Var\Bigl(\sum_\ell a_\ell\Bigr)+s^2\,\E\sum_\ell a_\ell^2.
\end{equation}
This follows by conditioning on \(\calL\). We write \(B_R=B(0,R)\), and \(C,c\) denote positive constants that depend only on \(q\) (or on nothing, for percolation), on \(\mu\) through \(M_2\), and on the indicated parameters. Their values may change from line to line.

\subsection{Percolation}

We use the notation of \cite[Section~4]{CN06}. A \emph{T-path} is a sequence of distinct hexagons in which consecutive hexagons are adjacent. For a Jordan set \(D\) of hexagons, \(\Delta D\) is its external site boundary (\emph{s-boundary}) and \(\partial D\) its topological boundary. Loops run along edges of \(\delta H\) and are simple; distinct loops are vertex-disjoint, since every vertex of \(\delta H\) has degree three. A loop on hexagon edges is determined by the colours of the hexagons adjacent to it. Every loop has diameter at least \(\delta\). We use Harris--FKG, the BK inequality for monotone events, and the Russo--Seymour--Welsh bound: for \(\delta\le r/C\), an annulus \(A(x,r,2r)\) whose hexagons all lie in \(\Dd^\delta\) contains a circuit of a given colour with probability at least \(c>0\) \cite[Chapters~2 and~11]{Gri99}.

\subsection{The random-cluster model}\label{sec:fk-inputs}

Let \(1\le q\le4\) in this subsection. We use the medial loops \(L_\delta\) of the critical measure \(\FK_\delta\) on \(\delta\Z^2\), drawn as in Section~\ref{sec:intro}. Every medial loop has diameter at least \(\delta\). A loop contained in a region is determined by the states of the edges whose midpoints lie on it. Lattice units are lengths divided by \(\delta\). We use the following inputs.

\begin{lemma}[Exact centering {\cite[Lemma~2.2]{Pei26}}]\label{lem:Z}
For \(z\) off the medial edges let \(N_\eta(z)=\#\{\ell\in L_\delta:\diam\ell<\eta,\ z\in\Int\ell\}\). Then \(m_\delta(\eta)=\E N_\eta(z)\) does not depend on \(z\), and for every compactly supported finite signed measure \(\nu\) that gives zero mass to the medial edges, \(\E\sum_{\diam\ell<\eta}\nu(\Int\ell)=m_\delta(\eta)\nu(\C)\).
\end{lemma}

\emph{Ratio mixing.} By \cite[Proposition~2.9]{DM22} there are \(c_{\mathrm{mix}}\in(0,1]\) and \(L_0<\infty\), depending only on \(q\in[1,4]\), such that for \(r\le R\) with \(R/r\ge L_0\), every graph \(G\supset\Lambda_R\) and every boundary condition, and all events \(A\) depending on the edges in \(\Lambda_r\) and \(B\) depending on the edges outside \(\Lambda_R\),
\begin{equation}\label{eq:mix}
 |\FK(A\cap B)-\FK(A)\FK(B)|\le(r/R)^{c_{\mathrm{mix}}}\FK(A)\FK(B).
\end{equation}
Here \(\Lambda_r\) is the box of radius \(r\) around a vertex. As recorded in \cite[Section~2.2]{Pei26}, \eqref{eq:mix} extends to the infinite-volume measure by finite-volume limits, to events depending on infinitely many edges outside \(\Lambda_R\) by a monotone class argument, and to nonnegative functions \(F\) of the edges in \(\Lambda_r\) and \(G\) of the edges outside \(\Lambda_R\), in the form \(|\E[FG]-\E F\,\E G|\le(r/R)^{c_{\mathrm{mix}}}\E F\,\E G\), by integrating over the level sets \(\{F>s\}\), \(\{G>t\}\). We write \(c=c_{\mathrm{mix}}\) when no confusion arises.

\begin{lemma}[Crossing tail {\cite[Lemma~A.1]{Pei26}}]\label{lem:T}
There are \(c,C>0\), depending only on \(q\), such that for every \(z\in\R^2\), \(\rho\ge1\) (lattice units) and \(k\ge1\), the number \(X\) of medial loops meeting both \(B_\rho(z)\) and \(\C\setminus B_{2\rho}(z)\) satisfies \(\Pp(X\ge k\mid\text{edges outside }A_z(\rho,2\rho))\le Ce^{-ck\log k}\).
\end{lemma}

\begin{lemma}[Local counts {\cite[Corollary~A.2]{Pei26}}]\label{lem:Tprime}
For \(0<\eta'\le1\) and \(\rho\ge16/\eta'\) (lattice units), the number \(Y\) of loops of diameter at least \(\eta'\rho\) meeting the open ball \(B_\rho(z)\) satisfies \(\Pp(Y\ge k\mid\text{edges outside }B_{2\rho}(z))\le C_{\eta'}e^{-c_{\eta'}k\log k}\). In particular every moment of \(Y\) is bounded uniformly in \(\rho\), \(z\) and \(\delta\).
\end{lemma}

Loops meeting a closed ball \(\bar B(z,\rho\delta)\) meet the open ball \(B(z,(\rho+1)\delta)\), so the counts for closed balls follow with \(\rho+1\) in place of \(\rho\).

\emph{One-arm bound.} By \cite[Proposition~2.2, (2.4)]{DM22}, the probability that the box \(\Lambda_r\) is connected to \(\partial\Lambda_R\) is at most \(C(r/R)^{c_1}\) for \(1\le r\le R\), with \(c_1>0\) depending on \(q\).

\emph{Matching topology.} The topology of Hypothesis~(H) is that of \cite[Section~1.2]{OAI223a}: collections of loops on the Riemann sphere, with \(\eps\)-matchings that cover all loops of spherical diameter greater than \(\eps\) and pair loops at distance at most \(\eps\). It is metrised by a separable metric \(D\) on the space \(\calS\) of locally finite collections \cite[Lemma~B.1]{Pei26}, so Skorokhod's representation theorem applies. Counts of loops in open sets of loops, products and sums of Borel loop functionals, and the set of pairs (collection, point on a loop) are Borel \cite[Lemma~B.2]{Pei26}, and the lattice collections are Borel random elements of \(\calS\) \cite[Lemma~B.3]{Pei26}.

\begin{lemma}[Continuum properties {\cite[Lemma~3.1 and its proof]{Pei26}}]\label{lem:P}
Assume Hypothesis~(H). Almost surely:
\begin{enumerate}
 \item[(P1)] for all \(a,R>0\), the number of loops of \(\Gamma\) of diameter greater than \(a\) meeting \(\bar B_R\) is finite, and has finite moments of all orders;
 \item[(P2)] for every fixed \(\eta>0\), no loop of \(\Gamma\) has diameter exactly \(\eta\);
 \item[(P3)] all loops of \(\Gamma\) are bounded, and the union of the loops is Lebesgue-null;
 \item[(P4)] in a coupling where \(L_{\delta_n}\to\Gamma\) almost surely in the matching topology, for every \(a,R>0\) and large \(n\), every lattice loop of diameter at least \(a\) meeting \(\bar B_R\) is matched to a loop of the finite family \(\calF=\{\gamma\in\Gamma:\diam\gamma\ge a/4,\ \gamma\cap B_{R+1}\ne\varnothing\}\), every loop of \(\calF\) is matched, matched pairs converge uniformly as Euclidean curves, and \(\ind(\ell_n,z)\ne0\iff\ind(\gamma,z)\ne0\) for large \(n\) whenever \(\ell_n\) is matched to \(\gamma\) and \(z\notin\gamma\).
\end{enumerate}
\end{lemma}

The proof in \cite{Pei26} derives (P1) from Lemma~\ref{lem:Tprime} by Fatou's lemma and lower semicontinuity of loop counts, (P2) from scale invariance, (P3) from the one-arm bound and the portmanteau theorem, and (P4) from (P1)--(P3) and a straight-line homotopy. In (P1) we use it with closed balls, which follows by enlarging \(R\).

\subsection{Counts and arm bounds}

\begin{lemma}[Random-cluster counts and arms]\label{lem:K}
Let \(1\le q\le4\).
\begin{enumerate}
 \item[(K1)] For \(0<\eta'\le1\) and \(\rho\ge32/\eta'\) (lattice units), the number of loops of diameter at least \(\eta'\rho\delta\) meeting \(\bar B(z,\rho\delta)\) has moments of all orders bounded uniformly in \(z\), \(\rho\), \(\delta\).
 \item[(K2)] Let \(16\delta\le a\) and \(b\ge4a\). The probability that some loop meets \(\bar B(z,a)\) and is not contained in \(B(z,b)\) is at most \(C(a/b)^{c_1}\).
 \item[(K3)] Under the assumptions of (K2), \(W=\#\{\ell:\ell\cap\bar B(z,a)\ne\varnothing,\ \ell\not\subset B(z,b)\}\) satisfies \(\E W^p\le C_p(a/b)^{c_1/2}\) for every \(p\ge1\).
\end{enumerate}
\end{lemma}

\begin{proof}
(K1) follows from Lemma~\ref{lem:Tprime} applied to the open ball of radius \(\rho+1\) and the diameter threshold \(\eta'\rho\ge(\eta'/2)(\rho+1)\). For (K2), the primal cluster bordering such a loop has vertices within \(\delta\) of every point of the loop (as in the proof of \cite[Lemma~3.1]{Pei26}). Let \(z'\in\delta\Z^2\) be a vertex nearest to \(z\) and \(s=(b-\delta)/\sqrt2-\delta\). Since \(\Lambda_s(z')\subset B(z,\sqrt2s+\delta/\sqrt2)\) and \(\sqrt2s+\delta/\sqrt2<b-\delta\), a vertex at distance at least \(b-\delta\) from \(z\) lies outside \(\Lambda_s(z')\). So the event implies that \(\Lambda_{a+2\delta}(z')\) is connected to \(\partial\Lambda_s(z')\). For \(b\ge4a\ge64\delta\) we have \(s\ge b/2\), and the one-arm bound gives probability at most \(C((a+2\delta)/s)^{c_1}\le C(a/b)^{c_1}\). For (K3), every loop counted by \(W\) meets \(B(z,1.1a)\) and leaves \(B(z,2.2a)\subset B(z,b)\), so \(W\) is at most the number of loops crossing \(A_z(1.1a,2.2a)\), which has moments of all orders by Lemma~\ref{lem:T}. Then \(\E W^p\le(\E W^{2p})^{1/2}\Pp(W\ge1)^{1/2}\) and (K2) give the claim.
\end{proof}

\begin{lemma}[Percolation counts and arms]\label{lem:PK}
Let \(\delta\le r/C\) in each statement.
\begin{enumerate}
 \item[(P-K1)] If \(A=A(x,r,2r)\) has all its hexagons in \(\Dd^\delta\), then the probability that at least \(k\) loops of \(L_\delta\) cross \(A\) is at most \((1-c)^k\).
 \item[(P-K2)] If \(B(y,3\sigma)\subset\Dd\) is at positive distance \(d_1\) from \(\partial\Dd\) and \(\sigma\ge C\delta\), the number \(n^*\) of loops of diameter at least \(\sigma/2\) meeting \(B(y,2\sigma)\) satisfies \(\E(n^*)^p\le C_p\), uniformly in \(y\), \(\sigma\) and \(\delta\le d_1/C\).
 \item[(P-K3)] If \(4a\le b\), \(a\ge C\delta\) and \(A(z,a,b)\subset\Dd\) has all its hexagons in \(\Dd^\delta\), then the probability that a loop meets \(\bar B(z,a)\) and leaves \(B(z,b)\) is at most \(C(a/b)^{c_1}\), and the number \(W\) of such loops satisfies \(\E W^p\le C_p(a/b)^{c_1/2}\).
 \item[(P-K4)] Let \(B(z_0,\rho)\subset\Dd\) and \(N=\#\{\ell\in L_\delta:\ell\surr\bar B(z_0,\rho)\}\). Then \(\Pp(N\ge k)\le2(1-c)^{\lfloor k/2\rfloor}\) with \(c=c(\rho,z_0)>0\), uniformly for \(z_0\) in compact subsets of \(\Dd\) and \(\delta\) small.
\end{enumerate}
\end{lemma}

\begin{proof}
(P-K1) If \(k\) loops cross \(A\), there are at least \(2k\) vertex-disjoint interface crossings of \(A\). Taken in circular order, the hexagons adjacent to consecutive crossings give monochromatic crossings of \(A(x,r+\delta,2r-\delta)\) of alternating colours, so there are at least \(k\) disjoint blue crossings. The BK inequality and the RSW bound \(\Pp(\text{one blue crossing})\le1-\Pp(\text{yellow circuit})\le1-c\) give the claim.

(P-K2) As in the proof of \cite[Corollary~A.2]{Pei26}, let \(G\) be the set of points of the grid \((\sigma/32)\Z^2\) within distance \(3\sigma\) of \(y\); it has \(O(1)\) elements. A loop of diameter at least \(\sigma/2\) through a point \(p\in B(y,2\sigma)\) crosses the annulus \(A(w,\sigma/32,\sigma/16)\) around the grid point \(w\in G\) nearest to \(p\), and all these annuli lie in \(B(y,3\sigma)\). If \(n^*\ge k\), one of them is crossed by at least \(k/|G|\) loops, so (P-K1) and a union bound give \(\Pp(n^*\ge k)\le C(1-c)^{k/C}\).

(P-K3) The hexagons on the blue side of a loop meeting \(\bar B(z,a)\) and leaving \(B(z,b)\) contain a blue crossing of \(A(z,a+\delta,b-\delta)\). Such a crossing forbids a yellow circuit in each of the \(\lfloor\log_2(b/a)\rfloor-1\) disjoint dyadic annuli in between, so independence and RSW bound its probability by \(C(a/b)^{c_1}\). Every loop counted by \(W\) crosses \(A(z,1.1a,2.2a)\), so (P-K1) gives \(\E W^{2p}\le C_p\), and \(\E W^p\le(\E W^{2p})^{1/2}\Pp(W\ge1)^{1/2}\).

(P-K4) Order the loops surrounding \(\bar B(z_0,\rho)\) as \(\ell_1,\ell_2,\dots\) from the outside in; they are nested Jordan curves around \(z_0\). The hexagons just inside \(\ell_j\) form a circuit of one colour \(c_{\mathrm{in}}(\ell_j)\), and \(c_{\mathrm{in}}(\ell_j)\) is the colour just outside \(\ell_{j+1}\): otherwise the inner boundary of the cluster of that circuit would be a further loop between \(\ell_j\) and \(\ell_{j+1}\) surrounding the ball. Since the two sides of a loop have different colours, \(c_{\mathrm{in}}(\ell_j)\) alternates in \(j\). So the inside circuits of \(\ell_1,\ell_3,\ell_5,\dots\) are disjoint circuits of one colour, made of hexagons of \(\Dd^\delta\), around \(B(z_0,\rho)\). For each colour, BK bounds the probability of \(j\) disjoint circuits of that colour around \(B(z_0,\rho)\) in \(\Dd^\delta\) by \(p^j\), where \(p\) is the probability of one such circuit. A path of the other colour from \(\partial B(z_0,\rho)\) to the outer layer of \(\Dd^\delta\) prevents such a circuit, and an RSW chain of boxes gives it probability at least \(c\), so \(p\le1-c\). Summing over the two colours gives the claim.
\end{proof}

\section{Uniform variance bounds by per-band tiling}\label{sec:variance}

A \emph{rule at scale} \(\sigma\) is a Borel function \(\mathsf R_\sigma(\ell,z)\in\{0,1\}\) of a loop and a point such that \(\mathsf R_\sigma(\ell,z)=1\) implies \(z\in\Int\ell\) and \(\diam\ell\in[\sigma/2,\sigma)\). Examples are \(\one\{z\in\Int\ell,\ \diam\ell\in[\sigma/2,\sigma)\}\), the same with the condition \(\ell\cap\bar B(z,\eps)\ne\varnothing\) added, and the same with \(\ell\surr\bar B(z,\eps)\) in place of \(z\in\Int\ell\). For bounded \(g\) put
\[
 Z_\sigma(g)=\sum_{\ell}\int g(z)\,\mathsf R_\sigma(\ell,z)\dd z.
\]
By Lemma~\ref{lem:elem}(b), if \(\mathsf R_\sigma(\ell,z)=1\) then \(\ell\subset\bar B(z,\diam\ell)\subset B(z,\sigma)\) (locality).

\begin{lemma}[Per-band variance, random-cluster model]\label{lem:V-fk}
Let \(1\le q\le4\) and \(c=c_{\mathrm{mix}}\). There is \(C<\infty\) depending only on \(q\) such that for all \(\delta>0\), \(R>0\), \(\sigma\in(0,R]\), every rule at scale \(\sigma\), and every \(g\) with \(\|g\|_\infty\le1\) and \(\supp g\subset B_R\),
\[
 \Var Z_\sigma(g)\le CR^4(\sigma/R)^{c}.
\]
\end{lemma}

\begin{proof}
If \(\sigma\le\delta\) then \(Z_\sigma=0\), because medial loops have diameter at least \(\delta\). Let \(\sigma>\delta\).

\emph{Tiles.} Tile \(\C\) by closed squares \(Q_i\) of side \(\sigma\) with centres \(y_i\), and let \(I\) index those that meet \(B_R\); then \(|I|\le16R^2/\sigma^2\). Put \(\tau_i=\int_{Q_i}g\sum_\ell\mathsf R_\sigma(\ell,\cdot)\), so that \(Z_\sigma=\sum_{i\in I}\tau_i\), and write \(\tau_i=\tau_i^+-\tau_i^-\) with \(\tau_i^\pm\ge0\), using \(g=g^+-g^-\).

\emph{Measurability.} By locality, every loop counted in \(\tau_i\) lies in \(B(y_i,\sigma+\sigma/\sqrt2)\subset B(y_i,2\sigma)\). A loop contained in a region is determined by the states of the edges whose midpoints lie on it, so \(\tau_i^\pm\) are measurable with respect to the edges with midpoints in \(B(y_i,2\sigma)\). These lie in the box \(\Lambda_{3\sigma}(y_i')\), where \(y_i'\in\delta\Z^2\) is a vertex nearest to \(y_i\).

\emph{Moments.} We have \(0\le\tau_i^\pm\le\sigma^2n_i^*\), where \(n_i^*\) is the number of loops of diameter at least \(\sigma/2\) contained in \(B(y_i,2\sigma)\). If \(\sigma\ge32\delta\), Lemma~\ref{lem:Tprime} with \(\rho=2\sigma/\delta\ge64\) and \(\eta'=1/4\) gives \(\E(n_i^*)^p\le C_p\). If \(\delta<\sigma<32\delta\), \(n_i^*\) is at most the number of medial edges in a ball of radius \(64\delta\), a constant. Hence \(\E(\tau_i^\pm)^2\le C\sigma^4\) and \(\E\tau_i^\pm\le C\sigma^2\).

\emph{Near pairs.} Let \(d=|y_i-y_{i'}|\). If \(d<12L_0\sigma\), Cauchy--Schwarz gives \(|\Cov(\tau_i,\tau_{i'})|\le C\sigma^4\). There are at most \(CL_0^2|I|\) such ordered pairs, contributing at most \(CR^2\sigma^2\).

\emph{Far pairs.} Let \(d\ge12L_0\sigma\). The edges with midpoints in \(B(y_{i'},2\sigma)\) lie outside \(\Lambda_{R'}(y_i')\) with \(R'=(d-4\sigma)/\sqrt2-\delta\ge d/4\), since \(d\ge12\sigma\) and \(\delta<\sigma\). Ratio mixing \eqref{eq:mix}, for nonnegative functions in infinite volume, between \(\Lambda_{3\sigma}(y_i')\) and the complement of \(\Lambda_{d/4}(y_i')\), whose ratio \(d/(12\sigma)\) is at least \(L_0\), gives for \(a,b\in\{+,-\}\)
\[
 |\Cov(\tau_i^a,\tau_{i'}^b)|\le(12\sigma/d)^{c}\,\E\tau_i^a\,\E\tau_{i'}^b\le C(\sigma/d)^{c}\sigma^4.
\]
For fixed \(i\), the number of \(i'\) with \(d\in[2^k\cdot12L_0\sigma,2^{k+1}\cdot12L_0\sigma)\) is at most \(CL_0^24^k\), and \(d\le4R\). Hence \(\sum_{i'\text{ far}}(\sigma/d)^{c}\le C\sum_{k\le\log_2(R/\sigma)}4^k2^{-kc}\le C(R/\sigma)^{2-c}\), and the far pairs contribute at most \(C|I|\sigma^4(R/\sigma)^{2-c}\le CR^4(\sigma/R)^{c}\).

Adding the two contributions, \(\Var Z_\sigma\le C(R^2\sigma^2+R^4(\sigma/R)^{c})\le CR^4(\sigma/R)^{c}\), since \(c\le1\) and \(\sigma\le R\).
\end{proof}

\begin{lemma}[Per-band variance, percolation]\label{lem:V-perc}
Let \(K\subset\Dd\) be compact with \(d_0=\dist(K,\partial\Dd)>0\), \(\supp g\subset K\), \(\|g\|_\infty\le1\), and \(0<\sigma\le d_0/8\). Then \(\Var Z_\sigma(g)\le C\sigma^2\) for every \(\delta\le d_0/16\), where \(C\) depends only on \(d_0\).
\end{lemma}

\begin{proof}
Use the same tiling; \(Z_\sigma=0\) unless \(\sigma\ge\delta\). Every loop counted in \(\tau_i\) lies in \(B(y_i,2\sigma)\), which is at distance at least \(d_0/2\) from \(\partial\Dd\) and so meets only hexagons of \(\Dd^\delta\). A loop is determined by the colours of the hexagons adjacent to it, all within \(\delta\) of it, so \(\tau_i\) is a function of the colours in \(B(y_i,2\sigma+\delta)\). Hence \(\tau_i\) and \(\tau_{i'}\) are independent once \(|y_i-y_{i'}|>7\sigma\), and those covariances vanish. For the near pairs, \(\E\tau_i^2\le\sigma^4\E(n_i^*)^2\le C\sigma^4\): for \(\sigma\ge C_0\delta\) by Lemma~\ref{lem:PK} (P-K2), and for \(\delta\le\sigma<C_0\delta\) because \(n_i^*\) is at most the number of hexagon edges in \(B(y_i,2C_0\delta)\). There are at most \(C|I|\le C/\sigma^2\) near pairs, so \(\Var Z_\sigma\le C\sigma^2\).
\end{proof}

\begin{lemma}[Weighted multi-scale field]\label{lem:Vprime}
Let \(\mathsf R(\ell,z)\in\{0,1\}\) be Borel with \(\mathsf R(\ell,z)=1\Rightarrow z\in\Int\ell\) and \(\diam\ell<\eta\). For \(g\) as above put \(a_\ell=\int g\,\mathsf R(\ell,\cdot)\) and \(X=\sum_\ell\xi_\ell a_\ell\). Then:
\begin{enumerate}
 \item[(a)] random-cluster model, \(1\le q\le4\), \(\eta\le R\): \(\Var X\le C\bigl(m^2R^4(\eta/R)^{c}+s^2R^2\eta^2\bigr)\);
 \item[(b)] percolation, \(\eta\le d_0/8\), \(\delta\le d_0/16\): \(\Var X\le CM_2\eta^2\).
\end{enumerate}
\end{lemma}

\begin{proof}
Put \(\sigma_j=\eta2^{-j}\) and \(\mathsf R_{\sigma_j}=\mathsf R\cdot\one\{\diam\ell\in[\sigma_j/2,\sigma_j)\}\), a rule at scale \(\sigma_j\). Then \(S=\sum_\ell a_\ell=\sum_{j\ge0}Z_{\sigma_j}(g)\), with finitely many nonzero terms, and by \eqref{eq:W}, \(\Var X=m^2\Var S+s^2\E\sum_\ell a_\ell^2\).

\emph{First term.} Minkowski's inequality over bands gives \((\Var S)^{1/2}\le\sum_j(\Var Z_{\sigma_j})^{1/2}\). For the random-cluster model this is at most \(CR^2\sum_j(\eta2^{-j}/R)^{c/2}\le CR^2(\eta/R)^{c/2}\) by Lemma~\ref{lem:V-fk}; for percolation it is at most \(C\sum_j\eta2^{-j}\le C\eta\) by Lemma~\ref{lem:V-perc}.

\emph{Second term.} In band \(j\), \(|a_\ell|\le|\Int\ell|\le\pi\sigma_j^2\), and \(a_\ell\ne0\) forces \(\ell\subset B_{R+\sigma_j}\) (respectively \(\ell\subset K+B(0,\sigma_j)\), and we put \(R=1\)). Cover this set by \(O((R/\sigma_j)^2)\) balls \(B(y,\sigma_j)\) with \(y\) on a grid of mesh \(\sigma_j\). Each such loop lies in some \(B(y,2\sigma_j)\), and the moment bounds in the proofs of Lemmas~\ref{lem:V-fk} and~\ref{lem:V-perc} give \(\E\#\{\text{band-}j\text{ loops with }a_\ell\neq0\}\le C(R/\sigma_j)^2\). Hence \(\E\sum_\ell a_\ell^2\le C\sum_j\sigma_j^4(R/\sigma_j)^2\le CR^2\eta^2\).
\end{proof}

\begin{remark}[Where the uniformity comes from]
The expected number of loops of diameter less than \(\eta\) around a point is of order \(\log(\eta/\delta)\). Mixing the whole small-loop count at once would therefore cost a product of means that is not uniform in \(\delta\). The proof never does this. Mixing is applied to one diameter band at a time, where every tile carries \(O(1)\) loops with uniformly bounded moments, and the bands are recombined by Minkowski's inequality, which needs no decorrelation between bands.
\end{remark}

\section{The cut-off swap on the lattice}\label{sec:swap}

For \(\eps>0\) and a lattice loop collection put
\[
 S^\eps_\delta(z)=\sum_\ell\xi_\ell\one\{\ell\surr\bar B(z,\eps)\},\qquad D^\eps_\delta(z)=\sum_\ell\xi_\ell\one\{z\in\Int\ell,\ \ell\cap\bar B(z,\eps)\ne\varnothing\},
\]
and \(\langle D^\eps_\delta,g\rangle=\int gD^\eps_\delta\). For \(z\) off the loops,
\begin{equation}\label{eq:split}
 \one\{z\in\Int\ell\}=\one\{\ell\surr\bar B(z,\eps)\}+\one\{z\in\Int\ell,\ \ell\cap\bar B(z,\eps)\ne\varnothing\}.
\end{equation}
The sum defining \(D^\eps_\delta(z)\) is finite, since its loops meet \(\bar B(z,\eps)\); \((z,\omega)\mapsto D^\eps_\delta(z)\) is jointly measurable, since at fixed \(\delta\) only finitely many loops meet a bounded set and each of them is determined by finitely many edges or hexagons.

\begin{lemma}[Lattice cut-off swap]\label{lem:W}
\begin{enumerate}
 \item[(a)] Random-cluster model, \(1\le q\le4\). There are \(C,c_2>0\) depending on \(q\) and \(M_2\) such that for \(g\) with \(\|g\|_\infty\le1\) and \(\supp g\subset B_R\), \(\eps\le R/4\) and \(\delta\le\eps/32\),
 \[
  \Var\langle D^\eps_\delta,g\rangle\le CR^4(\eps/R)^{c_2}.
 \]
 \item[(b)] Percolation. For \(\supp g\subset K\) as in Lemma~\ref{lem:V-perc}, \(\eps\le\eps_0(d_0)\) and \(\delta\le\eps/C\), \(\Var\langle D^\eps_\delta,g\rangle\le C_K\eps^{c_2}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(\eta=(\eps R)^{1/2}\in[2\eps,R/2]\) and split \(D^\eps_\delta=D_{<\eta}+D_{\ge\eta}\) according to \(\diam\ell<\eta\) or \(\diam\ell\ge\eta\).

\emph{Small loops.} \(\mathsf R(\ell,z)=\one\{z\in\Int\ell,\ \ell\cap\bar B(z,\eps)\ne\varnothing,\ \diam\ell<\eta\}\) is a rule as in Lemma~\ref{lem:Vprime}. Hence \(\Var\langle D_{<\eta},g\rangle\le C(R^4(\eta/R)^{c}+R^2\eta^2)\le CR^4(\eps/R)^{c/2}\).

\emph{Large loops.} \(|D_{\ge\eta}(z)|\le\sum_{\ell\in W_z}|\xi_\ell|\), where \(W_z\) is the set of loops of diameter at least \(\eta\) meeting \(\bar B(z,\eps)\). Each of them leaves \(B(z,\eta/2)\). If \(\eps\le R/64\), then \(\eta/2\ge4\eps\) and \(\eps\ge16\delta\), so Lemma~\ref{lem:K}(K3) and the independence of the weights give
\[
 \E D_{\ge\eta}(z)^2\le M_2\E|W_z|^2\le C(\eps/\eta)^{c_1/2}=C(\eps/R)^{c_1/4}.
\]
If \(R/64<\eps\le R/4\), then \(\eta\ge R/8\) and \(|W_z|\) has bounded moments by (K1), so the same bound holds with a larger constant. By Cauchy--Schwarz in \(z\), \(\E\langle D_{\ge\eta},g\rangle^2\le|B_R|\int_{B_R}\E D_{\ge\eta}(z)^2\dd z\le CR^4(\eps/R)^{c_1/4}\).

Since \(\Var(A+B)\le2\Var A+2\E B^2\), the claim holds with \(c_2=\min(c,c_1)/4\).

(b) The same argument with \(\eta=(\eps d_0)^{1/2}\le d_0/8\), Lemma~\ref{lem:Vprime}(b) for the small loops and Lemma~\ref{lem:PK}(P-K3) for the large ones; for \(z\in K\) the annulus \(A(z,\eps,\eta/2)\) lies in \(\Dd\) at distance at least \(d_0/2\) from \(\partial\Dd\).
\end{proof}

The point of Lemma~\ref{lem:W} is that it compares the lattice field with its own ball regularisation, uniformly in \(\delta\). The continuum limit is then taken at a fixed cut-off \(\eps\), where only finitely many loops matter, and the limit \(\eps\to0\) is supplied in the continuum by \cite[Theorem~4.1]{MWW15} for percolation and by Fatou's lemma for the random-cluster model.

\section{Loop-by-loop convergence for percolation}\label{sec:loops}

In this section we derive from the work of Camia and Newman \cite{CN06} that the loops of critical percolation in \(\Dd^\delta\) converge one by one, with matching labels, to the loops of \(\CLE_6\) in \(\Dd\). Page numbers refer to the arXiv version of \cite{CN06} (math/0605035v1, 45 pages). Camia and Newman write \(\gamma_j\) for exploration paths; we write \(\pi_j\) for the continuum \(\SLE_6\) path of step \(j\), run in the domain \(D_{j-1}\) from \(a_{j-1}\) to \(b_{j-1}\), and \(\pi^\delta_j\) for the discrete exploration path of step \(j\), run in \(D^\delta_{j-1}\) from \(x_{j-1}\) to \(y_{j-1}\). We keep \(\gamma_k\) and \(\ell^\delta_k\) for the loops formed at step \(k\). The metric on curves is the uniform metric modulo monotone reparametrisation \cite[(2)]{CN06}, written \(d\).

\subsection{The construction of Camia and Newman}\label{sec:cn-construction}

\emph{Continuum} \cite[Section~3]{CN06}. Start from \(D_0=\Dd\) with a monochromatic (oriented) boundary, \(a_0=-i\), \(b_0=i\). An \(\SLE_6\) path \(\pi\) from \(a\) to \(b\) in a Jordan domain \(D\) splits \(D\setminus\pi\) into components of four types (pp.~11--12): (1) and (2), components bounded by an excursion of \(\pi\) between successive visits to one of the two boundary arcs and the boundary segment between these visits; (3) and (4), components enclosed by the path alone, counterclockwise or clockwise. Components of type 1 have non-monochromatic boundary; the others are monochromatic. All domains are ordered by a deterministic priority rule, and each step runs an \(\SLE_6\) in the domain of highest priority. In a monochromatic domain the end points are chosen by a deterministic extremality rule (p.~14). In a non-monochromatic domain created by an excursion \(E\) from \(A\) to \(B\), the path runs from \(B\) to \(A\), and the step forms the loop \(E\) followed by the new path (p.~12, Figure~4; pp.~13--14). The construction produces a loop every time a non-monochromatic domain is used (p.~14). All domains in the construction are Jordan domains (p.~13 and the discussion after \cite[Corollary~5.1]{CN06}, p.~22). The loops formed form nested \(\CLE_6\) in \(\Dd\) \cite[p.~1]{SSW09}, \cite[p.~3]{She09}.

\emph{Discrete} \cite[Section~4]{CN06}. Start from \(D^\delta_0=\Dd^\delta\) with monochromatic blue s-boundary (p.~24, Remark~5.1). For a Jordan set \(D\) and e-vertices \(x,y\in\partial D\), the exploration path \(\pi_{D,x,y}\) is the b-path that separates the blue cluster of the right s-boundary \(\Delta_{x,y}D\) from the yellow cluster of the left s-boundary \(\Delta_{y,x}D\), with fictitious colours imposed on \(\Delta D\) (p.~15). It keeps yellow hexagons \(\Gamma_Y(\pi)\) on its left and blue hexagons \(\Gamma_B(\pi)\) on its right; \(\Gamma(\pi)=\Gamma_Y(\pi)\cup\Gamma_B(\pi)\). The components of \(D\setminus\Gamma(\pi)\) are of four types (p.~18): (1) s-boundary meeting \(\Gamma_Y(\pi)\) and \(\Delta_{y,x}D\); (2) meeting \(\Gamma_B(\pi)\) and \(\Delta_{x,y}D\); (3) only \(\Gamma_Y(\pi)\); (4) only \(\Gamma_B(\pi)\). For a blue domain, components of type 1 have \(\pm\) boundary condition and the others are monochromatic. In a \(\pm\) domain the exploration runs between the two colour-change e-vertices (p.~18, p.~20: ``the choice is the natural one''), and it traces the interface between the yellow and the blue part of the s-boundary.

\emph{The reorganised construction.} In the proof of \cite[Theorem~5]{CN06}, the discrete construction is reorganised so that its steps match those of the continuum one (p.~21, pp.~36--39). We use the following version, called R-CN\('\):
\begin{itemize}
 \item step \(k+1\) explores the discrete domain \(D^\delta_k\) that contains \(c_k\), the highest-ranking point of a fixed dense set in the continuum domain \(D_k\) used at step \(k+1\) (pp.~36--37);
 \item in a discrete domain with monochromatic s-boundary the exploration runs between the e-vertices closest to \(a_k\) and \(b_k\) (p.~36);
 \item in a discrete domain with \(\pm\) s-boundary it runs between its two colour-change e-vertices, the natural choice of pp.~18 and~20.
\end{itemize}
The third item is how we read the rule ``closest to the points \(a_1\) and \(b_1\)'' (p.~36) in \(\pm\) domains: with other end points the step would not trace a cluster interface. Camia and Newman describe the reorganisation as matching ``the order of exploration of domains'' (p.~21), with end points ``chosen to be close to those of the corresponding (coupled) continuum construction'' (p.~38). Lemma~\ref{lem:Mprime}(ii) below shows that the natural points are close in this sense. So the proof of \cite[Theorem~5]{CN06} applies to R-CN\('\):
\begin{itemize}
 \item \emph{First part.} The induction (pp.~36--37) uses \cite[Lemma~5.3]{CN06}, whose hypothesis is the convergence in law of \((\partial D^\delta_k,x_k,y_k)\) to \((\partial D_k,a_k,b_k)\). In \(\pm\) domains Lemma~\ref{lem:Mprime}(ii) supplies it. The convergence of the boundaries (\cite[Lemma~5.2]{CN06} and its adaptation on p.~37, with Lemma~\ref{lem:arms} below) does not depend on the end points.
 \item \emph{Second part} (the number \(K_\delta(\eps)\) of steps needed to find all loops of diameter greater than \(\eps\) is bounded in probability). The proof (pp.~31--35, 38--39) needs, at every step run in a labelled domain, a probability at least \(p_0>0\) that the maximal \(x\)- or \(y\)-distance shrinks. This is \cite[Lemma~6.4]{CN06} (p.~32) for steps with the original rule, which uses the natural points in \(\pm\) domains, and pp.~38--39 for steps with end points near continuum points. It also needs \cite[Lemma~6.6]{CN06} (p.~34), which does not depend on the rule. Each step of R-CN\('\) is of one of these two kinds.
\end{itemize}
We use \cite[Theorem~5]{CN06} as printed, for the construction R-CN\('\).

\subsection{The loop formed at a step}\label{sec:formed}

\emph{Continuum.} Step \(k\) forms a loop if and only if \(D_{k-1}\) is not monochromatic (p.~14). Then \(D_{k-1}\) was created at a step \(i<k\) as a type-1 component of \(D_{i-1}\setminus\pi_i\). It is bounded by an excursion \(E=\pi_i[t_0,t_1]\) between successive visits \(A=\pi_i(t_0)\neq B=\pi_i(t_1)\) to one arc of \(\partial D_{i-1}\), and by the arc segment between \(A\) and \(B\). Then \(a_{k-1}=B\), \(b_{k-1}=A\), and the loop is \(\gamma_k=E\oplus\pi_k\).

\emph{Discrete.} If \(D^\delta_{k-1}\) has \(\pm\) s-boundary, it is a component of \(D^\delta_{i'-1}\setminus\Gamma(\pi^\delta_{i'})\) created by a left excursion \(E^\delta\) of \(\pi^\delta_{i'}\) (p.~18). Each edge of \(E^\delta\) separates two hexagons of opposite colours, so it is an edge of a loop of \(L_\delta\); as \(E^\delta\) is connected and loops are vertex-disjoint, all its edges lie on one loop.

\begin{definition}\label{def:formed}
Let \(\ell^\delta(k)\) be the loop of \(L_\delta\) that contains \(E^\delta\). Step \(k\) \emph{forms} the loop \(\ell^\delta_k=\ell^\delta(k)\) if \(D^\delta_{k-1}\) has \(\pm\) s-boundary and no earlier step formed \(\ell^\delta(k)\).
\end{definition}

This is the rule of \cite[p.~21]{CN06}: ``Every time a region with \(\pm\) boundary conditions is used, a new loop, corresponding to the outer boundary contour of a cluster, is formed''. Step~4 of the proof of Lemma~\ref{lem:Mprime} shows that \(\ell^\delta(k)\) is the outer boundary of the cluster that borders \(E^\delta\) on the side of \(D^\delta_{k-1}\).

\emph{Pinches.} Camia and Newman describe this loop as \(E^\delta\) pasted to the new exploration path with two pieces of boundary (p.~18, p.~21). That description assumes that the region between \(E^\delta\) and the boundary is a single \(\pm\) component. In general it is not: wherever \(E^\delta\) comes within one hexagon of the boundary of its domain, the region splits into several \(\pm\) components, and the cluster boundary runs through several of them. Definition~\ref{def:formed} needs no pasting, and Lemma~\ref{lem:Mprime} shows that the other components lie in small balls around the end points of the excursion. We use the second part of \cite[Theorem~5]{CN06} only through the inequality ``every loop of diameter greater than \(\eps\) is formed, in the sense of Definition~\ref{def:formed}, within the first \(K_\delta(\eps)\) steps''. It holds whether finding a cluster boundary is read as the first use of one of its \(\pm\) components or as its complete tracing, since a loop is completely traced only after one of its \(\pm\) components has been used, and every such use forms the boundary of the same cluster (p.~21).

\subsection{Inputs}\label{sec:inputs}

\begin{enumerate}
 \item[(F1)] \emph{Boundaries} \cite{CN06}. All continuum domains are Jordan domains (\cite[Corollary~5.1]{CN06} and p.~22). In a coupling where the steps \(j<k\) converge, \(\partial D^\delta_j\to\partial D_j\) uniformly for \(j<k\). This is \cite[Lemma~5.2]{CN06} with its adaptation on p.~37 (see Remark~\ref{rem:cn-k3}); the adaptation concerns the step that p.~37 calls claim~(C), which is the three-arm step on p.~29 in the proof of \cite[Lemma~6.2]{CN06} (the label does not appear on p.~29 of the arXiv version). With probability tending to one, \(D^\delta_{k-1}\) is the component of \(D^\delta_{i-1}\setminus\Gamma(\pi^\delta_i)\) that contains \(c_{k-1}\) (pp.~36--37, and \cite[Lemma~6.2]{CN06} for the finitely many points \(c_j\)).
 \item[(F2)] \emph{\(\SLE_6\) facts} \cite{RS05}. Let \(\pi\) be \(\SLE_6\) in a Jordan domain \(D\) from \(a\) to \(b\), parametrised by \([0,1]\). Almost surely:
 \begin{enumerate}
  \item[(\(\alpha\))] \(\pi\) visits each of the two arcs of \(\partial D\) at times arbitrarily close to \(0\) and to \(1\); after time \(s\in(0,1)\) it stays in the closure of the component of \(D\setminus\pi[0,s]\) that has \(b\) on its boundary, and that closure does not contain \(a\). Hence \(\pi(t)\ne a\) for \(t>0\).
  \item[(\(\beta\))] \(\pi\cap\partial D\) contains no arc of \(\partial D\).
  \item[(\(\gamma\))] Visits to one arc are monotone from \(a\) towards \(b\), so the open arc between successive visits misses \(\pi\).
 \end{enumerate}
 By conformal invariance and Carath\'eodory's theorem it suffices to prove these for chordal \(\SLE_6\) in the half-plane from \(0\) to \(\infty\). For \(\kappa\in(4,8)\) every point of \(\bar{\mathbb H}\setminus\{0\}\) is swallowed and no point of \(\R\setminus\{0\}\) is hit \cite[Theorem~6.4, p.~29, and its proof, p.~31]{RS05}. Fubini's theorem then gives (\(\beta\)), and since swallowing a real point requires a visit to the real line beyond it, the half of (\(\alpha\)) near time \(1\) follows. For every \(t>0\) the hull \(K_t\) contains a half-disc around \(0\) \cite[Lemma~7.3, p.~33]{RS05}; this gives the half of (\(\alpha\)) near time \(0\), and it shows that the closure of the unbounded component of \(\mathbb H\setminus K_t\), in which the path stays after time \(t\), does not contain \(0\). Statement (\(\gamma\)) follows from (\(\alpha\)). As a consequence of (\(\alpha\)) and the classification of components, every component of \(D\setminus\pi\) has its boundary in \(\pi[s_0,s_1]\cup(\text{the arc between }\pi(s_0)\text{ and }\pi(s_1))\) for some \(0<s_0<s_1<1\), so its closure is at positive distance from \(a\) and \(b\). In particular \(A,B\notin\{a,b\}\).
 \item[(F3)] \emph{Boundary arms.} Lemma~\ref{lem:arms} below. Also \cite[p.~29 and the event \(A_u(\eps,\eps')\) of p.~37]{CN06}: if an exploration path of \(D^\delta_m\) comes within \(\eps'\) of \(u\in\partial D^\delta_m\), and the passage through \(B(u,\eps)\) that contains that time uses no edge of \(\partial D^\delta_m\) inside \(B(u,\eps)\), then \(D^\delta_m\cap(B(u,\eps)\setminus B(u,\eps'))\) contains two disjoint monochromatic T-crossings of one colour and one of the other.
 \item[(F4)] \emph{Lattice facts} \cite[pp.~15--18]{CN06}. Let \(D\) be a discrete domain with blue s-boundary (yellow is symmetric), explored from \(x\) to \(y\). Left excursions of \(\pi=\pi_{D,x,y}\) are the maximal subpaths that use no edge of the left boundary \(\partial_{y,x}D\). The \(\pm\) components of \(D\setminus\Gamma(\pi)\) are those of type 1. The s-boundary of each is a T-loop made of one yellow arc in \(\Gamma_Y(\pi)\) and one blue arc in \(\Delta_{y,x}D\), which meet at two colour-change edges; the exploration between the colour-change e-vertices is the set of edges separating the yellow cluster of the yellow arc from the blue cluster of the blue arc (pp.~15--16). Paths of different steps are edge-disjoint. A path of step \(m\) uses only edges with a hexagon of \(D^\delta_{m-1}\) on at least one side. Clockwise in the continuum corresponds to blue on the lattice (pp.~12--13, p.~18). While the types agree, the colours of the monochromatic children agree as well: in the discrete construction a type-3 child is enclosed by yellow hexagons of \(\Gamma_Y\), and children of types 2 and 4 by blue ones. The matching of these children with their continuum counterparts is the content of the proof of \cite[Lemma~6.2]{CN06}: the quasi-loop of explored hexagons around a type-3 or type-4 domain on p.~28, and the quasi-excursion around a type-1 or type-2 domain on p.~29.
\end{enumerate}

\begin{lemma}[Boundary three-arm bound]\label{lem:arms}
For \(m<C\) such that \(D^\delta_m\) has monochromatic s-boundary and \(u\in\partial D^\delta_m\), let \(\calT_u(\eps,\eps')\) be the event that \(D^\delta_m\cap(B(u,\eps)\setminus B(u,\eps'))\) contains three disjoint monochromatic T-crossings, not all of the same colour. Let \(\calT(\eps,\eps')\) be the union of these events over all such \(m\) and \(u\). Then for every \(\eps>0\),
\[
 \lim_{\eps'\to0}\limsup_{\delta\to0}\Pp(\calT(\eps,\eps'))=0.
\]
\end{lemma}

We use the two bounds of \cite[Lemma~6.1]{CN06} (pp.~25--26): for every \(\eps>0\),
\begin{equation}\label{eq:cn9}
 \lim_{\eps'\to0}\limsup_{\delta\to0}\Pp\Bigl(\bigcup_{v\in\Dd}A^\delta(v;\eps,\eps')\Bigr)=0,\qquad \lim_{\eps'\to0}\limsup_{\delta\to0}\Pp\Bigl(\bigcup_{v\in\partial\Dd}B^\delta(v;\eps,\eps')\Bigr)=0,
\end{equation}
where \(A^\delta(v;\eps,\eps')\) is the event that \(B(v,\eps)\setminus B(v,\eps')\) contains six disjoint monochromatic crossings, not all of the same colour, and \(B^\delta(v;\eps,\eps')\) the event that \(\Dd\cap(B(v,\eps)\setminus B(v,\eps'))\) contains three such crossings. These are (9) and (10) of \cite{CN06}. Their proofs rest on the bounds \(\Pp(A^\delta(v;\eps_1,\eps_2))\le c_1(\eps_2/\eps_1)^{2+\alpha}\) \cite[(11)]{CN06} and, for \(v\in\partial\Dd\), \(\Pp(B^\delta(v;\eps_1,\eps_2))\le c_2(\eps_2/\eps_1)^{1+\beta}\) \cite[(13)]{CN06}, valid for \(\delta\) small compared with \(\eps_2\), with \(\alpha,\beta>0\).

For \(m=0\), Lemma~\ref{lem:arms} is the second bound in \eqref{eq:cn9}. For later domains, Camia and Newman observe (p.~37, and Figure~12 on p.~38) that a hexagon \(\xi\) of the s-boundary of a domain generated by earlier explorations has three neighbours outside the domain that start three disjoint T-paths, two of one colour along the s-boundary and one of the other colour in the adjacent cluster; together with three crossings inside the domain this gives six crossings, and the first bound in \eqref{eq:cn9} applies uniformly in the centre. This needs the hexagons near \(u\) to be hexagons of \(\Dd^\delta\). It fails for hexagons of \(\Delta\Dd^\delta\), which have no percolation arms outside \(\Dd^\delta\), and for explored hexagons whose outside arms reach \(\Delta\Dd^\delta\) inside \(B(u,\eps)\). We split according to the distance to \(\partial\Dd\).

\begin{proof}[Proof of Lemma~\ref{lem:arms}]
Let \(u\in\partial D^\delta_m\), let \(\xi\) be a hexagon of \(\Delta D^\delta_m\) whose boundary contains \(u\), put \(d=\dist(u,\partial\Dd)\), let \(v\in\partial\Dd\) be a point nearest to \(u\), and let \(\eps'<\eps/8\). If \(\calT_u(\eps,\eps')\) occurs, \(D^\delta_m\) reaches distance \(\eps\) from \(u\), so its s-boundary, a T-loop around it, leaves \(B(u,\eps/2)\) in both directions from \(\xi\).

\emph{Case \(d\le2\eps'\).} The three crossings lie in \(D^\delta_m\subset\Dd\). Since \(B(u,\eps')\subset B(v,3\eps')\) and \(B(v,\eps/2)\subset B(u,\eps)\), each contains a crossing of \(\Dd\cap(B(v,\eps/2)\setminus B(v,3\eps'))\). So \(B^\delta(v;\eps/2,3\eps')\) occurs, and the union over these \(u\) has probability tending to zero by the second bound in \eqref{eq:cn9}, with \(\eps/2\) in place of \(\eps\).

\emph{Case \(d\ge\eps/2\).} For small \(\delta\), every hexagon meeting \(B(u,\eps/4)\) belongs to \(\Dd^\delta\), so the argument of \cite[p.~37]{CN06} applies inside \(B(u,\eps/4)\): the three outside T-paths from the neighbours of \(\xi\) and the three crossings inside \(D^\delta_m\) give six disjoint monochromatic crossings of \(B(u,\eps/4)\setminus B(u,\eps')\), not all of the same colour. The union over these \(u\) is contained in \(\bigcup_{w\in\Dd}A^\delta(w;\eps/4,\eps')\), whose probability tends to zero by the first bound in \eqref{eq:cn9}.

\emph{Case \(2\eps'<d<\eps/2\).} Every hexagon meeting \(B(u,d/2)\) belongs to \(\Dd^\delta\). As in the previous case, six disjoint monochromatic crossings, not all of one colour, cross \(B(u,d/2)\setminus B(u,\eps')\). In addition the three inside crossings, which lie in \(\Dd\), contain three crossings, not all of one colour, of \(\Dd\cap(B(v,\eps/2)\setminus B(v,3d))\) when \(d\le\eps/8\), since \(B(u,\eps')\subset B(v,3d)\) and \(B(v,\eps/2)\subset B(u,\eps)\). The two annuli are disjoint, so the two events are independent. We bound their union over \(u\) by a union bound over a grid. For \(k\ge1\) with \(d_k=2^k\eps'<\eps/2\), let \(S_k=\{w\in\Dd:d_k\le\dist(w,\partial\Dd)<2d_k\}\); it has area at most \(4\pi d_k\) and can be covered by \(N_k\le Cd_k/\eps'^2\) balls \(B(w,\eps')\) with \(w\in S_k\). For \(u\in B(w,\eps')\cap S_k\) and \(v_w\in\partial\Dd\) nearest to \(w\), the six crossings above contain six crossings of \(B(w,d_k/4)\setminus B(w,2\eps')\), and the three boundary crossings contain three crossings of \(\Dd\cap(B(v_w,\eps/2)\setminus B(v_w,4d_k))\) when \(d_k\le\eps/16\). These two annuli are disjoint. By \cite[(11) and (13)]{CN06} and independence, the probability that some \(u\in B(w,\eps')\cap S_k\) has both is at most
\[
 C\Bigl(\frac{\eps'}{d_k}\Bigr)^{2+\alpha}\Bigl(\frac{d_k}{\eps}\Bigr)^{1+\beta},
\]
where for \(d_k\le8\eps'\) or \(d_k>\eps/16\) we bound the corresponding factor by one and absorb it into \(C\). Summing over the balls and over \(k\),
\[
 \sum_k N_kC\Bigl(\frac{\eps'}{d_k}\Bigr)^{2+\alpha}\Bigl(\frac{d_k}{\eps}\Bigr)^{1+\beta}\le C\eps^{-1-\beta}\eps'^{\alpha}\sum_{k:\,d_k<\eps/2}d_k^{\beta-\alpha}.
\]
If \(\beta>\alpha\) the sum is at most \(C\eps^{\beta-\alpha}\); if \(\beta=\alpha\) it is at most \(C\log(\eps/\eps')\); if \(\beta<\alpha\) it is at most \(C\eps'^{\beta-\alpha}\). In each case the right-hand side tends to zero as \(\eps'\to0\), for fixed \(\eps\). Taking \(\limsup_{\delta\to0}\) first, then \(\eps'\to0\), and combining the three cases proves the lemma.
\end{proof}

\begin{remark}\label{rem:cn-k3}
The same situation arises in \cite[p.~37]{CN06} at the step \(k=3\): the domain \(D^\delta_2\) can be a type-2 child of \(\Dd^\delta\), so its s-boundary can contain hexagons of \(\Delta\Dd^\delta\), next to which the third outside arm need not exist. The three-case split above applies verbatim to the event \(A_u(\eps,\eps')\) used there, and with it the boundary convergence of later domains holds as stated by Camia and Newman. This is the form in which we use (F1).
\end{remark}

\subsection{Excursion and loop matching}\label{sec:Mprime}

We build the couplings step by step. For \(k\ge1\), let \(\Omega_k\) denote a probability space, obtained by Skorokhod's representation theorem after step \(k-1\), that carries the continuum construction and the constructions R-CN\('\) at the meshes of a sequence \(\delta_n\to0\), with
\[
 \pi^{\delta_n}_j\to\pi_j\ (1\le j<k)\quad\text{and}\quad\partial D^{\delta_n}_j\to\partial D_j\ (0\le j<k)\qquad\text{almost surely},
\]
where \(D_j\) is the domain used at step \(j+1\). The space \(\Omega_1\) exists trivially. The percolation configuration is carried along with the discrete construction by the transfer theorem \cite[Theorem~6.10]{Kal02}. In this subsection a statement holds \emph{with high probability} if its probability tends to one as \(n\to\infty\), and \(o(1)\) denotes a quantity that tends to zero in probability; we write \(\delta\) for \(\delta_n\).

\begin{lemma}[Excursion and loop matching]\label{lem:Mprime}
Let \(k\le C\), suppose that the conclusions below hold for all steps \(j<k\), and let \(D_{k-1}\) be created at step \(i<k\). Consider, in probability as \(\delta\to0\):
\begin{enumerate}
 \item[(i)] \emph{types:} \(\one\{D^\delta_{k-1}\text{ has }\pm\text{ s-boundary}\}-\one\{D_{k-1}\text{ is not monochromatic}\}\to0\);
 \item[(ii)] \emph{natural points:} on \(\{D_{k-1}\text{ not monochromatic}\}\), \(x_{k-1}\to B=a_{k-1}\) and \(y_{k-1}\to A=b_{k-1}\);
 \item[(iii)] \emph{excursion:} on the same event, \(d(E^\delta,E)\to0\), where \(E^\delta\) and \(E\) are the excursions that created \(D^\delta_{k-1}\) and \(D_{k-1}\);
 \item[(iv)] \emph{loop:} on the same event, \(d(\ell^\delta(k),\gamma_k)\to0\), and \(\ell^\delta(k)\neq\ell^\delta(j)\) for every \(j<k\) at which \(D_{j-1}\) is not monochromatic.
\end{enumerate}
Then (i)--(iii) hold on \(\Omega_k\). Consequently the paths of the first \(k\) steps and the boundaries \(\partial D^\delta_j\), \(j\le k\), converge jointly in law, so that \(\Omega_{k+1}\) exists, and (i)--(iv) hold on \(\Omega_{k+1}\). In particular, with high probability, step \(k\) forms a loop in the discrete construction if and only if it does in the continuum one, and the two loops are uniformly close.
\end{lemma}

The proof of (i)--(iii) for a step \(j\) uses only the almost sure convergence of the paths of the steps before \(j\) and of the boundaries \(\partial D^\delta_{j'}\), \(j'<j\); the proof of (iv) uses in addition the convergence of \(\pi^\delta_j\). So the conclusions for a step \(j<k\) hold on \(\Omega_k\) and \(\Omega_{k+1}\) as well.

\emph{The consequence.} On \(\Omega_k\), the end points of step \(k\) converge: in a monochromatic domain they are the e-vertices closest to \(a_{k-1}\) and \(b_{k-1}\), within \(o(1)\) of them since \(\partial D^\delta_{k-1}\to\partial D_{k-1}\); in a \(\pm\) domain this is (ii), with (i). Then \cite[Lemma~5.3]{CN06} gives \(\pi^\delta_k\to\pi_k\) in law, jointly with the earlier steps, and (F1) gives the joint convergence of \(\partial D^\delta_k\), as in the induction of \cite[pp.~36--37]{CN06}. This is the joint convergence in law claimed in the lemma, and Skorokhod's representation theorem, applied to the separable space of finite sequences of curves, gives \(\Omega_{k+1}\).

\begin{proof}
Steps~1--3 below work on \(\Omega_k\) and prove (i)--(iii). Steps~4--7 work on \(\Omega_{k+1}\), where in addition \(\pi^\delta_k\to\pi_k\) almost surely; Steps~1--3 apply there verbatim.

\emph{Reduction.} If \(D_{i-1}\) is not monochromatic, all domains created at step \(i\) are monochromatic, in the continuum (p.~14) and on the lattice (p.~21). By (i) at step \(i\), \(D^\delta_{i-1}\) is then \(\pm\) with high probability, so \(D^\delta_{k-1}\) is monochromatic and (i) holds. Assume from now on that \(D_{i-1}\) is monochromatic; by (i) at step \(i\) and (F4), with high probability \(D^\delta_{i-1}\) is monochromatic with the matching colour.

\emph{Notation.} By colour symmetry let \(D=D_{i-1}\) be clockwise (blue). Write \(\pi=\pi_i\), from \(a=a_{i-1}\) to \(b=b_{i-1}\), and \(L\) for the left arc of \(\partial D\) from \(b\) to \(a\); write \(D^\delta\), \(\pi^\delta\) and \(L^\delta\) for the discrete counterparts. Parametrise so that \(\sup_t|\pi^\delta(t)-\pi(t)|=o(1)\). Then \(L^\delta\to L\) uniformly, since \(\partial D^\delta\to\partial D\), \(x^\delta\to a\) and \(y^\delta\to b\). For \(\rho>0\) let \(\omega_L(\rho)\) be the largest diameter of a sub-arc of \(L\) whose end points are at distance at most \(\rho\); since \(L\) is a Jordan arc, \(\omega_L(\rho)\to0\) as \(\rho\to0\), and \(\omega_L(\rho)\ge\rho\) for \(\rho<\diam L\). By uniform convergence, a sub-arc of \(L^\delta\) whose end points are at distance at most \(\rho\) has diameter at most \(\omega_L(\rho+o(1))+o(1)\).

All thresholds below are conditions on the continuum outcome, of which only finitely many are imposed. For each threshold the probability that it fails tends to zero as its parameter tends to zero, the other parameters being fixed.

\emph{Step 1: excursion end points.} Assume \(D_{k-1}\) is not monochromatic, with \(E=\pi[t_0,t_1]\), \(A\), \(B\) as in Section~\ref{sec:formed} and \(0<t_0<t_1<1\) by (F2). Fix \(\eps_3>0\) and a level \(\eta\in(0,\eps_3/16)\), and then \(\eps\in(0,\eps_3/8]\), with the thresholds
\begin{enumerate}
 \item[(T1)] \(8\eps_3<|A-B|\);
 \item[(T2)] \(B(A,2\eps_3)\) and \(B(B,2\eps_3)\) miss the closed right arc \(\partial D\setminus L\) (the other arc);
 \item[(T3)] \(\omega_L(3\eps)\le\eta\).
\end{enumerate}
Since \(3\eps<\diam L\) by (T1), (T3) forces \(3\eps\le\eta\). For fixed \(\eps_3\) and \(\eta\), (T3) fails with probability tending to zero as \(\eps\to0\); (T1) and (T2) fail with probability tending to zero as \(\eps_3\to0\). Choose \(\tau>0\) with \(\pi[t_0,t_0+\tau]\subset B(A,\eps/2)\) and \(\pi[t_1-\tau,t_1]\subset B(B,\eps/2)\), and put \(r=\dist(\pi[t_0+\tau,t_1-\tau],L)\). Then \(r>0\) by (F2)(\(\gamma\)): there are no visits to \(L\) between \(t_0\) and \(t_1\), and \(\pi\ne a,b\) there.
\begin{itemize}
 \item With high probability \(\pi^\delta\) uses no edge of \(L^\delta\) during \([t_0+\tau,t_1-\tau]\), since it stays at distance at least \(r/2\) from \(L^\delta\).
 \item Let \(I\) be the maximal time interval containing \(t_0\) with \(\pi^\delta(I)\subset B(A,\eps)\). Then \(I\supset[t_0,t_0+\tau]\) and \(I\) ends before \(t_1-\tau\), because \(|\pi^\delta(t_1-\tau)-A|>\eps\).
 \item Fix \(\eps'<\eps/4\). If \(\pi^\delta\) uses no \(L^\delta\)-edge during \(I\), then, since \(|\pi^\delta(t_0)-A|=o(1)<\eps'/2\), (F3) gives \(\calT_u(\eps/2,\eps')\) at a point \(u\in\partial D^\delta\) within \(o(1)\) of \(A\); the right arc does not meet \(B(A,2\eps_3)\) by (T2).
 \item Otherwise the last \(L^\delta\)-edge used before time \(t_0+\tau\) ends at a time \(\sigma_0\in I\). Likewise, outside an event contained in \(\calT(\eps/2,\eps')\), the first \(L^\delta\)-edge used after time \(t_1-\tau\) starts at a time \(\sigma_1\) with \(\pi^\delta[t_1-\tau,\sigma_1]\subset B(B,\eps)\).
 \item So \(E^\delta=\pi^\delta[\sigma_0,\sigma_1]\) is a left excursion, with \(y''=\pi^\delta(\sigma_0)\in B(A,\eps)\) and \(x''=\pi^\delta(\sigma_1)\in B(B,\eps)\). Matching \([\sigma_0,t_0+\tau]\) with \([t_0,t_0+\tau]\) and \([t_1-\tau,\sigma_1]\) with \([t_1-\tau,t_1]\) monotonically gives \(d(E^\delta,E)\le3\eps/2+o(1)\).
 \item (1a) Every \(s\in[\sigma_0,\sigma_1]\) at which \(\pi^\delta(s)\) is within \(2\delta\) of \(L^\delta\) lies in \([\sigma_0,t_0+\tau]\cup[t_1-\tau,\sigma_1]\). Hence every \emph{contact} of \(E^\delta\), an edge between a hexagon of \(\Gamma_Y(E^\delta)\) and one of \(\Delta_{y,x}D^\delta\), lies in \(B(A,\eps+2\delta)\cup B(B,\eps+2\delta)\).
\end{itemize}

\emph{Step 2: non-monochromatic implies \(\pm\), and the natural points.} Let \(J\) be the closed curve formed by \(E^\delta\) followed by the sub-arc \(\beta_J\) of \(L^\delta\) from \(x''\) back to \(y''\).
\begin{itemize}
 \item \(E^\delta\) is a simple path, and since every vertex has degree three, a simple path through a vertex of \(L^\delta\) uses an edge of \(L^\delta\). Hence \(E^\delta\) meets \(L^\delta\) only at its end points, and \(J\) is a Jordan curve. Inside \(J\) the explored hexagons are exactly those of \(\Gamma_Y(E^\delta)\); paths are simple, so \(\pi^\delta\setminus E^\delta\) does not enter the interior of \(J\).
 \item Pick \(w\) in the open arc of \(L\) between \(A\) and \(B\) with \(|w-A|,|w-B|\ge|A-B|/2\). By (F2)(\(\gamma\)), \(r_w=\dist(w,\pi)>0\), and \(w\in\partial D_{k-1}\). By (F1), \(\partial D^\delta_{k-1}\) has a point within \(o(1)\) of \(w\). The s-boundary hexagon of \(D^\delta_{k-1}\) there is within \(2\delta+o(1)\) of \(w\), so it is not in \(\Gamma(\pi^\delta)\), which lies within \(\delta+o(1)\) of \(\pi\). It therefore belongs to \(\Delta_{y,x}D^\delta\), and it lies on \(\beta_J\): by uniform convergence to the injective arc \(L\), discrete boundary points near \(A\), \(w\) and \(B\) come in the same order.
 \item So \(D^\delta_{k-1}\) is a component of \(D^\delta\setminus\Gamma(\pi^\delta)\) (by (F1)) whose s-boundary meets \(\Delta_{y,x}D^\delta\). By (F4) it is a \(\pm\) component; it lies inside \(J\), on the \(D\)-side of \(\beta_J\). Its yellow arc is therefore in \(\Gamma_Y(E^\delta)\), and its two colour-change edges are contacts of \(E^\delta\), which by (1a) lie in \(B(A,\eps+2\delta)\cup B(B,\eps+2\delta)\).
 \item They are not both in one of the two balls. Otherwise the blue arc between them would be a sub-arc of \(L^\delta\) with end points at distance at most \(2\eps+4\delta\), hence of diameter at most \(\omega_L(3\eps)+o(1)\le\eta+o(1)<2\eps_3\); but it passes within \(o(1)\) of \(w\), at distance greater than \(4\eps_3-\eps-o(1)>2\eps_3\) from both end points by (T1). (This step uses only \(\omega_L(3\eps)<2\eps_3\).)
 \item The new exploration starts at the colour-change vertex on the side of \(x''\), the end of \(E^\delta\): the excursion is pasted to the new path between \(x'\) and \(x''\) (p.~18). So \(x_{k-1}\in B(B,\eps+2\delta)\) and \(y_{k-1}\in B(A,\eps+2\delta)\). As \(\eps\) is arbitrary, this proves (ii) and one half of (i).
\end{itemize}
The same argument shows that, along \(\beta_J\) from \(x''\) to \(y''\), all contacts in \(B(B,\eps+2\delta)\) come before the point near \(w\) and all contacts in \(B(A,\eps+2\delta)\) after it: a sub-arc of \(\beta_J\) with both end points in one ball has diameter at most \(\eta+o(1)\) and cannot reach the point near \(w\).

\emph{Step 3: monochromatic implies not \(\pm\).} Suppose \(D_{k-1}\) is monochromatic and \(D^\delta_{k-1}\) has \(\pm\) s-boundary, with blue arc \(\beta^\delta\). The arc \(\beta^\delta\) is connected and lies within \(\delta+o(1)\) of \(\partial D_{k-1}\) (by (F1)) and of \(L\).
\begin{itemize}
 \item \(D_{k-1}\) has type 2, 3 or 4, so its boundary lies in \(\pi\) and the right arc, which meets \(L\) only in \(\{a,b\}\). By (F2)(\(\beta\)), \(K_L=\partial D_{k-1}\cap L\) contains no arc of \(L\), and by (F2) it is a compact set at positive distance from \(a\) and \(b\), hence from the right arc. Since \(K_L\) contains no arc, for every \(\rho_0>0\) there is \(\theta>0\) such that every sub-arc of \(L\) within distance \(\theta\) of \(K_L\) has diameter less than \(\rho_0\). With uniform convergence this gives \(\diam\beta^\delta=o(1)\) on the event considered.
 \item Fix \(\eps>0\) with \(4\eps<\min(\dist(K_L,\partial D\setminus L),\diam D_{k-1})\), and let \(p\in\beta^\delta\). By (F1), \(\partial D^\delta_{k-1}\) has diameter greater than \(2\eps\), so the yellow arc leaves \(B(p,\eps)\). Its two end segments are disjoint yellow crossings of \(A(p,\rho,\eps)\), where \(\rho=\diam\beta^\delta+2\delta\).
 \item At a colour-change edge, the end hexagon of the yellow arc lies in \(\Gamma_Y(\pi^\delta)\). The blue hexagons on the right of \(\pi^\delta\) from there until \(\pi^\delta\) first leaves \(B(p,\eps)\) form a blue crossing; \(\pi^\delta\) does leave \(B(p,\eps)\), since its end points are near \(a\) and \(b\). These are hexagons of \(D^\delta\): the right arc does not meet \(B(p,\eps)\), and along \(L^\delta\) the right-hand hexagon of the path is inside \(D^\delta\).
 \item So \(\calT_u(\eps/2,2\rho)\) occurs at a point \(u\in\partial D^\delta\) within \(\rho\) of \(p\). For fixed \(\eps'\), \(2\rho<\eps'\) with high probability. Hence
 \[
  \Pp(D_{k-1}\text{ monochromatic},\ D^\delta_{k-1}\ \pm)\le\Pp(\calT(\eps/2,\eps'))+\Pp(\text{threshold on }\eps\text{ fails})+o(1).
 \]
 Letting \(\delta\to0\), then \(\eps'\to0\) (Lemma~\ref{lem:arms}), then \(\eps\to0\), gives the other half of (i).
\end{itemize}

\emph{Step 4: the loop is the outer boundary of one cluster.} On the event of Steps~1--2, let \(\calC\) be the yellow cluster that contains \(\Gamma_Y(E^\delta)\). It is connected, since consecutive left hexagons of a path that uses no \(L^\delta\)-edge are adjacent, and they are real yellow hexagons of \(D^\delta\).
\begin{itemize}
 \item (4a) \(\calC\) lies inside \(J\). A yellow T-path leaving the interior of \(J\) would cross \(E^\delta\), across whose edges the two hexagons have opposite colours, or \(\beta_J\), outside which lies \(\Delta_{y,x}D^\delta\), which is blue.
 \item (4b) \(\ell^\delta(k)\) is the outer boundary of \(\calC\). The blue hexagons \(\Gamma_B(E^\delta)\) are joined, through the blue right-hand chain of \(\pi^\delta\) and the right s-boundary, to \(\Delta D^\delta\). This is a connected set disjoint from \(\calC\) that surrounds \(D^\delta\supset\calC\), so it lies in the unbounded component of \(\C\setminus\calC\). Hence every edge of \(E^\delta\) lies on the outer boundary of \(\calC\).
 \item (4c) The unexplored components inside \(J\) are \(\pm\) components, whose s-boundary meets \(\Gamma_Y(E^\delta)\) and the hexagons outside \(\beta_J\), or components enclosed by \(\Gamma_Y(E^\delta)\) alone (type 3).
 \item (4d) Let \(e\) be an edge of \(\ell^\delta(k)\setminus E^\delta\), separating a hexagon \(h_\calC\in\calC\) from a blue hexagon \(h_B\). Then \(e\) borders a hexagon of a \(\pm\) component inside \(J\), or \(e\) is a contact. Indeed, if \(h_\calC\) or \(h_B\) lies in a type-3 component, that component is enclosed by \(\calC\) and \(e\) lies on an inner boundary of \(\calC\); and \(h_B\) is not explored, since only yellow hexagons are explored inside \(J\).
 \item (4e) The edges of \(\ell^\delta(k)\) that border hexagons of \(D^\delta_{k-1}\) are exactly the edges of \(\pi^\delta_k\). Such an edge separates \(h_\calC\), which is joined inside \(D^\delta_{k-1}\) to the yellow arc, from \(h_B\). The hexagon \(h_B\) is joined inside \(D^\delta_{k-1}\) to the blue arc: otherwise a yellow crossing of \(D^\delta_{k-1}\) between two points of the yellow arc separates it from the blue arc, \(h_B\) lies in a bounded component of \(\C\setminus\calC\), and \(e\) is not on the outer boundary. So these are edges separating the two clusters of (F4), that is, edges of \(\pi^\delta_k\). Conversely, each edge of \(\pi^\delta_k\) is of this kind and lies on \(\ell^\delta(k)\) by (4b), since its blue side is joined to the blue arc, which is part of \(\Delta D^\delta\).
\end{itemize}

\emph{Step 5: the rest is small.} Let \(P\ne D^\delta_{k-1}\) be a \(\pm\) component inside \(J\).
\begin{itemize}
 \item Its blue arc is the sub-arc of \(\beta_J\) between two consecutive contacts; distinct \(\pm\) components have blue arcs with disjoint interiors, and the part of \(\beta_J\) near \(w\) belongs to \(D^\delta_{k-1}\). By the ordering of contacts at the end of Step~2, both end points of the blue arc of \(P\) lie in the same ball, say \(B(A,\eps+2\delta)\). So the blue arc has diameter at most \(\omega_L(3\eps)+o(1)\le\eta+o(1)\), and it lies in \(B(A,\eps+\eta+o(1))\subset B(A,2\eta)\), using \(3\eps\le\eta\).
 \item Suppose the s-boundary of \(P\) leaves \(B(A,\eps_3)\). Let \(u\in\partial D^\delta\) be a point on an edge of a hexagon of the blue arc of \(P\). The blue arc lies in \(B(u,2\eta)\), and \(B(u,\eps_3/2)\subset B(A,\eps_3)\) since \(|u-A|<2\eta+\delta<\eps_3/2\). So the yellow arc of \(P\), a simple T-path in \(\Gamma_Y(E^\delta)\), leaves \(B(u,\eps_3/2)\), and its two end segments are disjoint yellow crossings of \(B(u,\eps_3/2)\setminus B(u,2\eta)\). The right-hand hexagons of \(E^\delta\), from a contact at an end of the blue arc of \(P\) until \(E^\delta\) first leaves \(B(u,\eps_3/2)\), form a blue crossing of the same annulus: they are blue, consecutive ones are adjacent, and they are hexagons of \(D^\delta\), because \(E^\delta\) uses no \(L^\delta\)-edge there and the right arc does not meet \(B(A,2\eps_3)\) by (T2). So \(\calT_u(\eps_3/2,2\eta)\) occurs.
 \item Hence, outside an event of probability at most \(\Pp(\calT(\eps_3/2,2\eta))+o(1)\), every such \(P\), and every contact, lies in \(B(A,\eps_3)\cup B(B,\eps_3)\).
 \item By (4d)--(4e), \(\ell^\delta(k)\setminus(E^\delta\cup\pi^\delta_k)\) then consists of edges within \(\delta\) of \(B(A,\eps_3)\cup B(B,\eps_3)\).
\end{itemize}

\emph{Step 6: convergence of the loop.} \(E^\delta\) and \(\pi^\delta_k\) are edge-disjoint sub-paths of the simple closed curve \(\ell^\delta(k)\): edges of \(E^\delta\) border only explored hexagons, and edges of \(\pi^\delta_k\) border hexagons of \(D^\delta_{k-1}\).
\begin{itemize}
 \item So \(\ell^\delta(k)=E^\delta\oplus\alpha_1\oplus(\pi^\delta_k\text{ or its reversal})\oplus\alpha_2\), where \(\alpha_1,\alpha_2\) are arcs within \(2\delta\) of \(B(A,\eps_3)\cup B(B,\eps_3)\).
 \item \(\alpha_1\) starts at \(x''\in B(B,\eps)\) and is connected, and the two balls are far apart by (T1). So \(\alpha_1\subset B(B,\eps_3+2\delta)\), and it ends at the end point of \(\pi^\delta_k\) in that ball, which is \(x_{k-1}\). Likewise \(\alpha_2\subset B(A,\eps_3+2\delta)\) runs from \(y_{k-1}\) to \(y''\).
 \item Parametrise \(\gamma_k=E\oplus\{B\}\oplus\pi_k\oplus\{A\}\), with constant pieces; curves are taken modulo monotone reparametrisation (p.~8). Then
 \[
  d(\ell^\delta(k),\gamma_k)\le\max\bigl(d(E^\delta,E),\ \eps_3+2\delta,\ d(\pi^\delta_k,\pi_k)\bigr)\le2\eps_3+o(1).
 \]
 \item Let \(\vartheta>0\) and \(\theta>0\). Choose \(\eps_3\le\theta/3\) such that (T1) and (T2) fail with probability less than \(\vartheta\); then \(\eta\in(0,\eps_3/16)\) with \(\limsup_\delta\Pp(\calT(\eps_3/2,2\eta))<\vartheta\) (Lemma~\ref{lem:arms}); then \(\eps\le\eps_3/8\) such that (T3) fails with probability less than \(\vartheta\); then \(\eps'<\eps/4\) with \(\limsup_\delta\Pp(\calT(\eps/2,\eps'))<\vartheta\). The bad events of Steps~1--5 have total probability at most
 \[
  \Pp(\calT(\eps/2,\eps'))+\Pp(\calT(\eps_3/2,2\eta))+\Pp(\text{(T1)--(T3) fail})+o(1),
 \]
 so \(\limsup_\delta\Pp(d(\ell^\delta(k),\gamma_k)>\theta)\le5\vartheta\). In other words, the limits are taken in the order \(\delta\to0\), \(\eps'\to0\), \(\eps\to0\), \(\eta\to0\), \(\eps_3\to0\), and the probability of the bad event still tends to zero. This proves (iii) and the first part of (iv).
\end{itemize}

\emph{Step 7: distinct loops.} Let \(j<k\) with \(D_{j-1}\) not monochromatic, and suppose \(\ell^\delta(j)=\ell^\delta(k)=\ell\).
\begin{itemize}
 \item If \(E^\delta_j=E^\delta_k\), then \(D^\delta_{j-1}\) is a \(\pm\) component inside \(J\) other than \(D^\delta_{k-1}\). By Step~5 it lies in \(B(A,\eps_3)\cup B(B,\eps_3)\), whereas \(\partial D^\delta_{j-1}\to\partial D_{j-1}\), which has positive diameter.
 \item Otherwise \(E^\delta_j\) is edge-disjoint from \(E^\delta_k\cup\pi^\delta_k\): by (F4) paths of different steps are edge-disjoint, distinct excursions of one path are edge-disjoint, and \(\pi^\delta_k\) runs in a \(\pm\) domain while \(E^\delta_j\) belongs to a path run in a monochromatic one. So \(E^\delta_j\subset\ell\setminus(E^\delta_k\cup\pi^\delta_k)\), which lies within \(\delta\) of \(B(A_k,\eps_3)\cup B(B_k,\eps_3)\). As \(E^\delta_j\) is connected and the two balls are far apart by (T1), it lies within \(\delta\) of one ball, so \(\diam E^\delta_j\le2\eps_3+2\delta\). This contradicts \(\diam E^\delta_j\to\diam E_j>0\), which follows from (iii) at step \(j\), once \(4\eps_3<\diam E_j\).
\end{itemize}
Both cases have probability tending to zero. With (i) at the steps \(j<k\), this shows that step \(k\) forms \(\ell^\delta(k)\) with high probability.
\end{proof}

Steps~1, 3 and~5 use only the boundary arm bound of Lemma~\ref{lem:arms}, uniformly in the centre; this is the bound Camia and Newman use for the same purpose in the proof of \cite[Lemma~6.2]{CN06} (p.~29) and on p.~37. Steps~2, 4, 6 and~7 are deterministic, given the coupling.

\subsection{Matched convergence}

\begin{lemma}[Matched convergence]\label{lem:M}
Let \(K(\eps)=\sup\{k:\text{step }k\text{ forms a loop and }\diam\gamma_k>\eps\}\).
\begin{enumerate}
 \item[(M1)] For every \(C\) and every sequence \(\delta_n\to0\) there are a subsequence (still written \(\delta_n\)) and a coupling of the continuum construction with the constructions R-CN\('\) at mesh \(\delta_n\) such that almost surely, for every \(k\le C\) and all large \(n\), discrete step \(k\) forms a loop if and only if continuum step \(k\) does, and then \(d(\ell^{\delta_n}_k,\gamma_k)\to0\).
 \item[(M2)] Each loop of \(L_\delta\) is formed at most once, and every loop of \(L_\delta\) of diameter greater than \(\eps\) is formed within the first \(K_\delta(\eps)\) steps.
 \item[(M3)] The loops \(\gamma_k\) form nested \(\CLE_6\) in \(\Dd\).
 \item[(M4)] \(K(\eps)<\infty\) almost surely. For all \(\eps,\vartheta>0\) there is \(C\) with \(\Pp(K(\eps)>C)<\vartheta\) and \(\limsup_\delta\Pp(K_\delta(\eps)>C)<\vartheta\).
\end{enumerate}
\end{lemma}

\begin{proof}
(M1) We argue by induction on \(k\le C\), starting from \(\Omega_1\). Given \(\Omega_k\), Lemma~\ref{lem:Mprime} applied to step \(k\) gives the joint convergence in law of the first \(k\) steps, and Skorokhod's representation theorem gives \(\Omega_{k+1}\), on which the conclusions of Lemma~\ref{lem:Mprime} hold for all steps \(j\le k\). On \(\Omega_{C+1}\), Lemma~\ref{lem:Mprime}(i) and (iv) give the claims of (M1) in probability for each \(k\le C\); pass to a subsequence along which they hold almost surely for the finitely many \(k\le C\).

(M2) The first claim holds by Definition~\ref{def:formed}. The second is the second part of \cite[Theorem~5]{CN06}, in the form discussed in Section~\ref{sec:formed}.

(M3) The continuum loop process is, by definition, the set of loops formed by the construction (p.~14). It is nested \(\CLE_6\) in \(\Dd\) \cite[p.~1]{SSW09}, \cite[p.~3]{She09}.

(M4) Fix \(C<C'\) and use (M1) with \(C'\) in place of \(C\). Then
\[
 \{\exists k\in(C,C']:\diam\gamma_k>\eps\}\subset\liminf_n\{\exists k\in(C,C']:\text{step }k\text{ forms }\ell^{\delta_n}_k\text{ with }\diam\ell^{\delta_n}_k>\eps/2\},
\]
and the right-hand event is contained in \(\liminf_n\{K_{\delta_n}(\eps/2)>C\}\), since each loop is formed once (M2). By Fatou's lemma for events, \(\Pp(\exists k\in(C,C']:\diam\gamma_k>\eps)\le\limsup_\delta\Pp(K_\delta(\eps/2)>C)\). Let \(C'\to\infty\): \(\Pp(K(\eps)>C)\le\limsup_\delta\Pp(K_\delta(\eps/2)>C)\), which tends to zero as \(C\to\infty\) by the second part of \cite[Theorem~5]{CN06}.
\end{proof}

\section{Proof of Theorem~\ref{thm:perc}}\label{sec:perc-proof}

Fix a compact \(K\subset\Dd\) with \(d_0=\dist(K,\partial\Dd)>0\). For a loop \(\ell\), \(\eps>0\) and bounded \(f\) put
\[
 a^\eps_\ell(f)=\int f(z)\one\{\ell\surr\bar B(z,\eps)\}\dd z,\qquad\langle S^\eps_\delta,f\rangle=\sum_{\ell\in L_\delta}\xi_\ell a^\eps_\ell(f),
\]
and define \(\langle S^\eps,f\rangle=\sum_k\xi_{\gamma_k}a^\eps_{\gamma_k}(f)\) in the same way over the loops of \(\CLE_6\) in \(\Dd\).

\begin{lemma}[Fixed cut-off convergence, percolation]\label{lem:C-perc}
Let \(f_1,\dots,f_k\in L^\infty(K)\) and \(\eps\in(0,d_0/8)\). Then \((\langle S^\eps_\delta,f_i\rangle)_i\to(\langle S^\eps,f_i\rangle)_i\) in law, and \(\sup_{\delta\le\delta_0}\E\langle S^\eps_\delta,f_i\rangle^2<\infty\) for some \(\delta_0>0\). Hence the means converge as well.
\end{lemma}

\begin{proof}
\emph{Only loops of diameter greater than \(2\eps\) contribute}, by Lemma~\ref{lem:elem}(a).

\emph{Moments.} The contributing loops are of two kinds. Loops meeting \(K+B(0,d_0/2)\) with diameter greater than \(2\eps\) have uniformly bounded moments of their number: put \(\sigma=\min(4\eps,d_0/8)\), cover \(K+B(0,d_0/2)\) by \(O(\sigma^{-2})\) balls \(B(y,2\sigma)\) with \(y\in K+B(0,d_0/2)\), and apply Lemma~\ref{lem:PK}(P-K2) to each; here \(B(y,3\sigma)\) is at distance at least \(d_0/8\) from \(\partial\Dd\), and every loop counted has diameter at least \(\sigma/2\). A loop missing \(K+B(0,d_0/2)\) has constant index on each of the finitely many components \(\calC\) of this set (Lemma~\ref{lem:elem}(c)), so it contributes only if it surrounds a whole component; the number of loops surrounding a component is at most \(N(z_\calC,d_0/2)\) for a point \(z_\calC\) of it, which has geometric tails by (P-K4). Hence \(\E\langle S^\eps_\delta,f\rangle^2\le\|f\|_1^2M_2\E N^2\) is bounded uniformly in \(\delta\), where \(N\) is the number of contributing loops.

\emph{Characteristic functions.} Let \(\psi\) be the characteristic function of \(\mu\). Given the loops,
\[
 \E\Bigl[\exp\Bigl(i\sum_it_i\langle S^\eps_\delta,f_i\rangle\Bigr)\Bigm|L_\delta\Bigr]=\prod_{\ell\in L_\delta}\psi\Bigl(\sum_it_ia^\eps_\ell(f_i)\Bigr),
\]
and similarly in the continuum. Fix \(\vartheta>0\), take \(C\) from Lemma~\ref{lem:M}(M4) for \(2\eps\) and \(\vartheta\), and use the coupling of (M1) along a subsequence of a given sequence \(\delta_n\to0\). On \(G_{n,C}=\{K_{\delta_n}(2\eps)\le C,\ K(2\eps)\le C\}\), both products run over the loops formed in the first \(C\) steps only, by (M2), since all other factors equal \(\psi(0)=1\). By (M1), for large \(n\), step \(j\le C\) forms a loop in both constructions or in neither. It remains to show that \(a^\eps_{\ell^{\delta_n}_j}(f)\to a^\eps_{\gamma_j}(f)\) almost surely for each such \(j\). Fix \(z\notin\gamma_j\) with \(\dist(z,\gamma_j)\neq\eps\).
\begin{itemize}
 \item If \(\dist(z,\gamma_j)>\eps\), then for large \(n\) the loop \(\ell^{\delta_n}_j\) misses \(\bar B(z,\eps)\), and \(\ind(\ell^{\delta_n}_j,z)=\ind(\gamma_j,z)\) by a straight-line homotopy between uniformly close parametrisations that avoids \(z\).
 \item If \(\dist(z,\gamma_j)<\eps\), both indicators vanish for large \(n\).
\end{itemize}
The exceptional points form a null set. First, \(\gamma_j\) is Lebesgue-null almost surely: by (P-K3) and the portmanteau theorem, the probability that a fixed \(z\) lies within \(\rho\) of a continuum loop of diameter greater than \(\eta'\) is at most \(C(\rho/\eta')^{c_1}\); let \(\rho\to0\), then \(\eta'\to0\), and apply Fubini's theorem. Second, the level set \(\{\dist(\cdot,\gamma_j)=\eps\}\) of the distance to a compact set is Lebesgue-null: no point of it is a density point, since the open ball of radius \(\eps\) around a nearest point of \(\gamma_j\) fills a fixed fraction of every small ball around it. Dominated convergence gives the almost sure convergence of each \(a^\eps\), and the continuity of \(\psi\) gives the convergence of the products on \(G_{n,C}\). Hence the difference of the characteristic functions at mesh \(\delta_n\) and in the continuum is at most \(2\Pp(G_{n,C}^c)+o(1)\), and \(\limsup_n\Pp(G_{n,C}^c)\le2\vartheta\). Since every sequence \(\delta_n\to0\) has a subsequence along which this holds, and the limit does not depend on the coupling, the convergence in law holds as \(\delta\to0\). The means converge by the uniform second moments.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:perc}]
Fix \(f_1,\dots,f_k\in L^\infty(K)\) and put \(X^\delta=(\langle\bar h_\delta,f_i\rangle)_i\) and \(Y^{\eps,\delta}=(\langle S^\eps_\delta,f_i\rangle-\E\langle S^\eps_\delta,f_i\rangle)_i\).
\begin{enumerate}
 \item By \eqref{eq:split}, \(h_\delta=S^\eps_\delta+D^\eps_\delta\) off the loops, which form a null set. So \(X^\delta-Y^{\eps,\delta}=(\langle D^\eps_\delta,f_i\rangle-\E\langle D^\eps_\delta,f_i\rangle)_i\), and Lemma~\ref{lem:W}(b) gives \(\limsup_\delta\E|X^\delta-Y^{\eps,\delta}|^2\le C_K\eps^{c_2}\sum_i\|f_i\|^2_\infty\).
 \item By Lemma~\ref{lem:C-perc}, \(Y^{\eps,\delta}\to Y^\eps=(\langle S^\eps,f_i\rangle-\E\langle S^\eps,f_i\rangle)_i\) in law. By Fubini's theorem and the convention of Section~\ref{sec:conventions},
 \[
  \langle S^\eps,f\rangle-\E\langle S^\eps,f\rangle=\int f(z)\bigl(S_z(\eps)-\E S_z(\eps)\bigr)\dd z=\langle h_\eps,f\rangle,
 \]
 the field of \cite[(1.2)]{MWW15} integrated against \(f\).
 \item By \cite[Theorem~4.1]{MWW15} with \(\eps_1\equiv\eps\), \(\eps_2\equiv\eps'\le\eps\) and the compact set \(K\), \(\E\langle h_\eps-h_{\eps'},f\rangle^2\le\|f\|_\infty^2C_0\eps^{c}\). So \(\langle h_\eps,f\rangle\) is Cauchy in \(L^2\), and for \(f\in C_c^\infty(\Dd)\) its \(L^2\) limit equals the almost sure limit \(\langle h,f\rangle\) of \cite[Theorem~1.1]{MWW15}. For bounded \(f\) this limit is our definition of \(\langle h,f\rangle\).
 \item By \cite[Theorem~3.2]{Bil99}, applied with steps 1--3, \(X^\delta\to(\langle h,f_i\rangle)_i\) in law.
\end{enumerate}

\emph{Sobolev convergence.} Let \(g\in L^\infty(K)\) be complex valued. Then \(\E|\langle\bar h_\delta,g\rangle|^2\le C_K\|g\|_\infty^2\) uniformly in \(\delta\le\delta_0\): the loops of diameter less than \(d_0/8\) contribute at most \(C\|g\|_\infty^2\) by Lemma~\ref{lem:Vprime}(b) with \(\eta=d_0/8\), and the others are counted by (P-K2) and (P-K4), as in the proof of Lemma~\ref{lem:C-perc}. For \(\chi\in C_c^\infty(\Dd)\) and \(e_{-k}(x)=e^{-ik\cdot x}\), this gives
\[
 \E\|\chi\bar h_\delta\|^2_{H^{-1-\nu/2}}=\int_{\R^2}(1+|k|^2)^{-1-\nu/2}\,\E|\langle\bar h_\delta,\chi e_{-k}\rangle|^2\dd k\le C,
\]
uniformly in \(\delta\). Since \(H^{-1-\nu/2}\) embeds compactly into \(H^{-1-\nu}\) for distributions supported in a fixed compact set (Rellich), the laws of \(\bar h_\delta\) are tight in \(H^{-1-\nu}_{\mathrm{loc}}(\Dd)\). Every limit point has the finite-dimensional laws of \(h\) on a countable dense family of test functions, by the first part, so the limit is \(h\). Finally, by Fatou's lemma the bound \(\E|\langle h,\chi e_{-k}\rangle|^2\le C\) passes to the limit, so \(\E\|\chi h\|^2_{H^{-1-\nu/2}}<\infty\) and \(h\in H^{-1-\nu}_{\mathrm{loc}}(\Dd)\) almost surely.
\end{proof}

\section{The random-cluster model: proof of Theorem~\ref{thm:fk}}\label{sec:fk}

Throughout this section \(1\le q<4\), and \(f\in\calT_0\) has support in \(B_R\).

\subsection{The lattice field}

\begin{lemma}[Finiteness and mean zero]\label{lem:fk-finite}
For \(f\in\calT_0\), the sum \(\langle h_\delta,f\rangle=\sum_\ell\xi_\ell\int_{\Int\ell}f\) has at most \(C(R/\delta+1)^2\) nonzero terms, \(\E\langle h_\delta,f\rangle^2<\infty\), and \(\E\langle h_\delta,f\rangle=0\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:elem}(c), a loop that misses \(B_R\) has constant index on \(B_R\), so its term is \(0\) or \(\xi_\ell\int f=0\). A loop meeting \(B_R\) contains a medial edge meeting \(\bar B_R\), and distinct loops use distinct edges, so the number \(N\) of such loops is at most \(C(R/\delta+1)^2\), deterministically. Hence \(\E\langle h_\delta,f\rangle^2\le\|f\|_1^2M_2N^2<\infty\). For the mean, Lemma~\ref{lem:Z} with \(\nu=f\dd z\), which does not charge the medial edges, gives \(\E\sum_{\diam\ell<\eta}\int_{\Int\ell}f=m_\delta(\eta)\int f=0\). Letting \(\eta\to\infty\), with dominating function \(\|f\|_1\,\#\{\ell\text{ meeting }B_R\}\), gives \(\E\langle h_\delta,f\rangle=m\cdot0=0\).
\end{proof}

\subsection{Fixed cut-off}

For a loop \(\ell\) and \(\eps>0\) let \(a^\eps_\ell(f)=\int f(z)\one\{\ell\surr\bar B(z,\eps)\}\dd z\), \(\langle S^\eps_\delta,f\rangle=\sum_{\ell\in L_\delta}\xi_\ell a^\eps_\ell(f)\), and \(\langle S^\eps,f\rangle=\sum_{\gamma\in\Gamma}\xi_\gamma a^\eps_\gamma(f)\).

\begin{lemma}[Fixed cut-off convergence, random-cluster model]\label{lem:C-fk}
Assume Hypothesis~(H). For \(f_1,\dots,f_k\in\calT_0\) with supports in \(B_R\) and \(\eps>0\), the sums \(\langle S^\eps_\delta,f_i\rangle\) and \(\langle S^\eps,f_i\rangle\) have almost surely finitely many nonzero terms, and \((\langle S^\eps_\delta,f_i\rangle)_i\to(\langle S^\eps,f_i\rangle)_i\) in law. Moreover \(\sup_{\delta\le\delta_0(\eps)}\E\langle S^\eps_\delta,f_i\rangle^2<\infty\), so the means converge.
\end{lemma}

\begin{proof}
\emph{Contributing loops.} If \(\ell\cap\bar B_{R+\eps}=\varnothing\), then \(\one\{\ell\surr\bar B(z,\eps)\}\) is constant for \(z\in B_R\) by Lemma~\ref{lem:elem}(c), and \(a^\eps_\ell(f)=0\). A nonzero \(a^\eps_\ell\) also needs \(\diam\ell>2\eps\). So only loops meeting \(\bar B_{R+\eps}\) with diameter greater than \(2\eps\) contribute. On the lattice their number has moments bounded uniformly in \(\delta\le\delta_0(\eps)\), by Lemma~\ref{lem:K}(K1); for \(\Gamma\) it is almost surely finite by Lemma~\ref{lem:P}(P1).

\emph{Characteristic functions.} As in the proof of Lemma~\ref{lem:C-perc}, \(\E\exp(i\sum_it_i\langle S^\eps_\delta,f_i\rangle)=\E\Phi(L_\delta)\) with
\[
 \Phi(\calL)=\prod_{\ell\in\calL}\psi\Bigl(\sum_it_ia^\eps_\ell(f_i)\Bigr),
\]
which is bounded and Borel on the matching space \cite[Lemma~B.2]{Pei26}, and similarly for \(\Gamma\).

\emph{Continuity.} \(\Phi\) is continuous at \(\Gamma\) for almost every realisation of \(\Gamma\). Fix a realisation in the full-measure event of Lemma~\ref{lem:P}(P1)--(P3), and let \(\calL_n\) be lattice collections with \(\eps_n\)-matchings to \(\Gamma\), \(\eps_n\to0\). By Lemma~\ref{lem:P}(P4) with \(a=2\eps\) and radius \(R+\eps\), for large \(n\): every lattice loop of diameter greater than \(2\eps\) meeting \(\bar B_{R+\eps}\) is matched into the finite family \(\calF\) of loops of \(\Gamma\) of diameter at least \(\eps/2\) meeting \(B_{R+\eps+1}\); every loop of \(\calF\) is matched; matched pairs are uniformly close as Euclidean curves; loops of \(\Gamma\) outside \(\calF\), and lattice loops not matched into \(\calF\), have \(a^\eps=0\). For a matched pair \((\ell_n,\gamma)\), \(a^\eps_{\ell_n}(f)\to a^\eps_\gamma(f)\) by the argument of Lemma~\ref{lem:C-perc}: for \(z\notin\gamma\) with \(\dist(z,\gamma)\ne\eps\) the indicators converge, the exceptional set is null by (P3) and the density-point argument, and dominated convergence applies. So \(\Phi(\calL_n)\to\Phi(\Gamma)\).

The continuous mapping theorem \cite[Theorem~2.7]{Bil99} gives \(\E\Phi(L_\delta)\to\E\Phi(\Gamma)\). The means converge by the uniform second moments.
\end{proof}

\subsection{Mean zero in the continuum}

\begin{lemma}[Whole-plane mean zero]\label{lem:E}
Assume Hypothesis~(H). For \(f\in\calT_0\) and \(\eps>0\), \(\E\langle S^\eps,f\rangle=0\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:C-fk}, \(\langle S^\eps,f\rangle=\sum_\gamma\xi_\gamma a^\eps_\gamma(f)\) has finitely many nonzero terms, and the number of loops meeting \(\bar B_{R+\eps}\) with diameter greater than \(2\eps\) has finite mean by (P1). So
\[
 \E\langle S^\eps,f\rangle=m\,\E\sum_\gamma a^\eps_\gamma(f)=m\int f(z)\,\E N'(z)\dd z,
\]
where \(N'(z)=\#\{\gamma:\gamma\cap\bar B_{R+\eps}\ne\varnothing,\ \gamma\surr\bar B(z,\eps)\}\).
Fix \(M>R+\eps\). For \(z\in B_R\) we have \(N'(z)=A_M(z)-B_M\), where
\[
 A_M(z)=\#\{\gamma:\gamma\surr\bar B(z,\eps),\ \text{not}\ \gamma\surr\bar B(0,M)\},
\]
and \(B_M\) is the number of loops that miss \(\bar B_{R+\eps}\), have nonzero index on it, and do not surround \(\bar B(0,M)\). Indeed, a loop surrounding \(\bar B(z,\eps)\) either meets \(\bar B_{R+\eps}\), and then cannot surround \(\bar B(0,M)\), or misses it and has nonzero index on all of it. By Lemma~\ref{lem:elem}(c), \(B_M\) does not depend on \(z\). Both counts have finite expectation, since the loops counted meet \(\bar B(0,M)\) and have diameter at least \(2\eps\). As \(\int f=0\), \(\int f\,\E N'=\int f\,\E A_M\).

Let \(A'_M(z)\) be \(A_M(z)\) with \(\bar B(0,M)\) replaced by \(\bar B(z,M)\). By the translation invariance of whole-plane \(\CLE_\kappa\) \cite[Theorem~A.1]{MWW15}, \(\E A'_M(z)\) does not depend on \(z\). Since \(\bar B(z,\eps)\subset\bar B(0,M)\cap\bar B(z,M)\), and surrounding a ball implies surrounding every ball inside it,
\begin{multline*}
 A_M(z)-A'_M(z)=\#\{\gamma:\gamma\surr\bar B(z,M),\ \text{not}\ \gamma\surr\bar B(0,M)\}\\
 -\#\{\gamma:\gamma\surr\bar B(0,M),\ \text{not}\ \gamma\surr\bar B(z,M)\}.
\end{multline*}
The point reflection \(u\mapsto z-u\), a rotation by \(\pi\) about \(z/2\), preserves the law of \(\Gamma\) \cite[Theorem~A.1]{MWW15} and exchanges the two balls, so the two counts have equal expectations. These are finite: each loop counted surrounds one of the two balls and not the other, so it meets the other ball (it surrounds the centre of the first ball, which lies in the second ball), and it has diameter at least \(2M\). Hence \(\E A_M(z)=\E A'_M(z)\) is constant in \(z\), and \(\int f\,\E A_M=0\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fk}}

The first sentence of the theorem is Lemma~\ref{lem:fk-finite}, and the finiteness and mean zero of \(\langle S^\eps,f\rangle\) are Lemmas~\ref{lem:C-fk} and~\ref{lem:E}. Fix \(f_1,\dots,f_k\in\calT_0\) with supports in \(B_R\), and put \(X^\delta=(\langle h_\delta,f_i\rangle)_i\) and \(Y^{\eps,\delta}=(\langle S^\eps_\delta,f_i\rangle-\E\langle S^\eps_\delta,f_i\rangle)_i\).
\begin{enumerate}
 \item By \eqref{eq:split} and Lemma~\ref{lem:fk-finite}, \(X^\delta-Y^{\eps,\delta}=(\langle D^\eps_\delta,f_i\rangle-\E\langle D^\eps_\delta,f_i\rangle)_i\). For \(\eps\le R/4\) and \(\delta\le\eps/32\), Lemma~\ref{lem:W}(a) gives \(\E|X^\delta-Y^{\eps,\delta}|^2\le CR^4(\eps/R)^{c_2}\sum_i\|f_i\|_\infty^2\).
 \item By Lemmas~\ref{lem:C-fk} and~\ref{lem:E}, \(Y^{\eps,\delta}\to Y^\eps=(\langle S^\eps,f_i\rangle)_i\) in law. This holds jointly for any finite set of values of \(\eps\), by applying Lemma~\ref{lem:C-fk} to all of them at once.
 \item \(Y^\eps\) is Cauchy in \(L^2\) as \(\eps\to0\). Indeed \(Y^{\eps,\delta}-Y^{\eps',\delta}\) is the centred vector \((\langle D^{\eps'}_\delta-D^\eps_\delta,f_i\rangle)_i\), so \(\E|Y^{\eps,\delta}-Y^{\eps',\delta}|^2\le4CR^4(\eps/R)^{c_2}\sum_i\|f_i\|_\infty^2\) for \(\eps'\le\eps\). The joint convergence in step~2 and Fatou's lemma in law \cite[Theorem~3.4]{Bil99} give the same bound for \(\E|Y^\eps-Y^{\eps'}|^2\). Define \(\langle h^\C,f_i\rangle\) as the \(L^2\) limit of \(Y^\eps_i\). For each finite family it is almost surely linear in \(f\), since the \(Y^\eps\) are.
 \item By \cite[Theorem~3.2]{Bil99}, \(X^\delta\to(\langle h^\C,f_i\rangle)_i\) in law.\qedhere
\end{enumerate}

\subsection{A uniform bound and the corollaries}

\begin{lemma}[Uniform \(L^2\) bound]\label{lem:U}
For \(g\in L^\infty(B_R)\), real or complex, with \(\int g=0\), and \(\delta\le R/32\),
\[
 \E|\langle h_\delta,g\rangle|^2\le CR^4\|g\|_\infty^2.
\]
Under Hypothesis~(H) the same bound holds for \(\langle h^\C,g\rangle\), and \(\E|\langle S^\eps,g\rangle|^2\le CR^4\|g\|_\infty^2\) for \(\eps\le R/4\).
\end{lemma}

\begin{proof}
Split the loops by diameter less than \(R\) or at least \(R\). The small part has mean \(m\,m_\delta(R)\int g=0\) by Lemma~\ref{lem:Z}, and its variance is bounded by Lemma~\ref{lem:Vprime}(a) with \(\eta=R\). The large part is bounded by \(\|g\|_1\sum|\xi_\ell|\) over the loops of diameter at least \(R\) meeting \(B_R\), whose number has bounded moments by (K1). The bound for \(h^\C\) follows by Fatou's lemma in law from Theorem~\ref{thm:fk}. For \(S^\eps\), Fatou's lemma gives \(\E|\langle S^\eps,g\rangle|^2\le\liminf_\delta[\Var\langle S^\eps_\delta,g\rangle+|\E\langle S^\eps_\delta,g\rangle|^2]\); the means tend to \(0\) by Lemmas~\ref{lem:C-fk} and~\ref{lem:E}, and \(\Var\langle S^\eps_\delta,g\rangle\le2\Var\langle h_\delta,g\rangle+2\Var\langle D^\eps_\delta,g\rangle\), which Lemma~\ref{lem:W}(a) bounds for \(\eps\le R/4\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:diam}]
Let \(h^{\ge\eta}_\delta\) be the lattice field built from the loops of diameter at least \(\eta\). The difference \(\langle h_\delta-h^{\ge\eta}_\delta,f\rangle\) is the small-loop field with rule \(\one\{z\in\Int\ell,\ \diam\ell<\eta\}\); it has mean zero by Lemma~\ref{lem:Z} and variance at most \(CR^4(\eta/R)^{c}\) by Lemma~\ref{lem:Vprime}(a). The pairing \(\langle h^{\ge\eta}_\delta,f\rangle\) converges in law to \(\sum_{\diam\gamma\ge\eta}\xi_\gamma\int_{\Int\gamma}f\), jointly with the \(\langle S^\eps_\delta,f\rangle\), by the argument of Lemma~\ref{lem:C-fk}; its continuity at \(\Gamma\) uses that no loop of \(\Gamma\) meeting \(\bar B_{R+1}\) has diameter exactly \(\eta\), which is Lemma~\ref{lem:P}(P2). The lattice bound \(\E|\langle h^{\ge\eta}_\delta-S^\eps_\delta,f\rangle-\E\langle h^{\ge\eta}_\delta-S^\eps_\delta,f\rangle|^2\le C(\eta^{c}+\eps^{c_2})\), from step~1 above and the small-loop bound, passes to the limit by Fatou's lemma. Both continuum means vanish: the lattice mean of \(\langle h^{\ge\eta}_\delta,f\rangle\) is \(0\) by Lemma~\ref{lem:Z} and the moments are uniform, and for \(\langle S^\eps,f\rangle\) we use Lemma~\ref{lem:E}. So \(\E|\sum_{\diam\gamma\ge\eta}\xi_\gamma\int_{\Int\gamma}f-\langle S^\eps,f\rangle|^2\le C(\eta^{c}+\eps^{c_2})\), and the two \(L^2\) limits agree almost surely.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sobolev}]
Let \(\chi\in C_c^\infty(\C)\) and apply Lemma~\ref{lem:U} with \(g=\chi e_{-k}-(\int\chi e_{-k})\psi_0\), which has mean zero, support in a fixed ball and \(\|g\|_\infty\le C\). This gives \(\E|\langle\tilde h_\delta,\chi e_{-k}\rangle|^2\le C\) uniformly in \(k\) and \(\delta\), hence \(\sup_\delta\E\|\chi\tilde h_\delta\|^2_{H^{-1-\nu/2}}<\infty\). Rellich's theorem gives tightness in \(H^{-1-\nu}_{\mathrm{loc}}(\C)\), and Theorem~\ref{thm:fk}, applied to the test functions \(g-(\int g)\psi_0\in\calT_0\), identifies all limit points.
\end{proof}

The same Fourier argument, with dominated convergence in \(k\), shows that \(\E\|\chi(\tilde S^\eps-\tilde h)\|^2_{H^{-2}}\to0\) as \(\eps\to0\) for \(\chi\in C_c^\infty(\C)\), where \(\langle\tilde S^\eps,g\rangle=\langle S^\eps,g-(\int g)\psi_0\rangle\). Indeed, for each \(k\), \(\E|\langle S^\eps-h^\C,\chi e_{-k}-(\int\chi e_{-k})\psi_0\rangle|^2\to0\) by the definition of \(h^\C\) as an \(L^2\) limit, and it is bounded uniformly in \(\eps\le\eps_0\) and \(k\) by Lemma~\ref{lem:U}. We use this in Section~\ref{sec:domains}.

\section{Growing domains: proof of Proposition~\ref{prop:domains}}\label{sec:domains}

\begin{lemma}[Loop count between two balls]\label{lem:G}
Assume Hypothesis~(H). There is \(\nu_*\in[0,\infty)\) such that for whole-plane \(\CLE_\kappa\), every \(u\in\C\) and \(0<a<b\),
\[
 \E\#\{\gamma\in\Gamma:\gamma\surr\bar B(u,a),\ \text{not}\ \gamma\surr\bar B(u,b)\}=\nu_*\log(b/a).
\]
\end{lemma}

\begin{proof}
A loop counted meets \(\bar B(u,b)\), since otherwise it would surround \(\bar B(u,b)\) by Lemma~\ref{lem:elem}(c), and it has diameter at least \(2a\). So the expectation is finite by Lemma~\ref{lem:P}(P1). By translation and scale invariance \cite[Theorem~A.1]{MWW15} it equals \(G(\log(b/a))\) for a function \(G\). It is additive, \(G(x+y)=G(x)+G(y)\), because a loop surrounding the middle ball surrounds the smaller one, and it is nondecreasing; hence it is linear.
\end{proof}

This is the whole-plane counterpart, for loops surrounding balls, of the identity \(\E\#\{n:a\le V_n<b\}=\nu_{\mathrm{typical}}(b-a)\) for the log-inradii of the nested whole-plane loops, which Miller, Watson and Wilson obtain from translation invariance in their proof of \cite[Lemma~2.6]{MWW15}.

\begin{proof}[Proof of Proposition~\ref{prop:domains}]
Fix \(f=f_i\); the joint case is identical. Put \(M_n=\dist(0,\partial D_n)\) and let \(\Phi\) be a bounded Lipschitz function.

\emph{Step 1: coupling.} By \cite[Theorem~A.1]{MWW15} with \(z=0\) and radius \(r\), whole-plane \(\CLE_\kappa\) \(\Gamma_\C\) and \(\CLE_\kappa\) \(\Gamma_{D_n}\) in \(D_n\) can be coupled so that, on an event \(E_n\) of probability at least \(1-C(r/M_n)^\alpha\), there is a conformal map \(\varphi:\Omega_\C\to\Omega_D\) with the following properties. Here \(\Omega_\C\) and \(\Omega_D\) are the components containing \(0\) of the complements of the loops surrounding \(B(0,r)\); both contain \(B(0,r)\). As in \cite[p.~33]{MWW15}, \(\Gamma|_{B(0,r)+}\) denotes the loops of \(\Gamma\) in this component; we include the loops in its closure that touch its boundary, other than those surrounding \(B(0,r)\) (see below). The map carries \(\Gamma_\C|_{B(0,r)+}\) to \(\Gamma_{D_n}|_{B(0,r)+}\), and \(|\varphi'-1|<\eta_n=C(r/M_n)^\alpha\). Moreover \(\varphi(0)=0\): in the proof of \cite[Theorem~A.1]{MWW15} (p.~35) the comparison map \(\psi\) satisfies \(\psi(0)=0\) and \(\psi'(0)=1\), and the whole-plane limit (p.~36) composes maps that fix \(0\). Transfer the weights along \(\varphi\) on \(E_n\) and use fresh weights elsewhere; given the loops, the weights of \(\Gamma_{D_n}\) are still independent with law \(\mu\).

Loops of \(\Gamma|_{B(0,r)+}\) may touch \(\partial\Omega\), where \(\Omega\) is \(\Omega_\C\) or \(\Omega_D\) and \(\partial\Omega\) lies on the innermost loop surrounding \(B(0,r)\), since \(\kappa>4\). We read the conformal map of \cite[Theorem~A.1]{MWW15} as a conformal map \(\varphi:\Omega_\C\to\Omega_D\) that carries each loop to a loop, as its proof provides. For \(u\in B(0,r)\) the index of such a loop at \(u\) is unchanged by a small homotopy that pushes the loop into \(\Omega\) and avoids \(B(0,r)\). So \(\one\{\varphi(\gamma)\surr\bar B(\varphi(u),\eps)\}=\one\{\gamma\surr\varphi^{-1}(\bar B(\varphi(u),\eps))\}\) for balls inside \(B(0,r)\).

\emph{Step 2: other loops contribute nothing.} A loop outside \(\Gamma|_{B(0,r)+}\) either surrounds \(B(0,r)\), so that its coefficient is \(\int f=0\), or misses the connected set \(\Omega\) and has coefficient \(0\) by Lemma~\ref{lem:elem}(c). This holds on both sides.

\emph{Step 3: change of variables.} Put \(g=(f\circ\varphi)|\varphi'|^2\) on \(\Omega_\C\). Then \(\int g=\int f=0\), \(\supp g\subset B(0,3r/4)\) for large \(n\), and the Cauchy estimates give \(\|g-f\|_{C^2}\le C_f\eta_n\). For \(u\in B(0,3r/4)\),
\[
 \bar B(u,\eps(1-2\eta_n))\subset\varphi^{-1}\bigl(\bar B(\varphi(u),\eps)\bigr)\subset\bar B(u,\eps(1+2\eta_n)).
\]
Hence, on \(E_n\), with \(S^{D}(\eps)\) and \(S^\C(\eps)\) the ball-regularised fields of the two ensembles,
\begin{multline*}
 \bigl|\langle S^{D_n}(\eps),f\rangle-\langle S^\C(\eps),g\rangle\bigr|\\
 \le\|g\|_\infty\int_{B(0,r)}\sum_\gamma|\xi_\gamma|\,\one\bigl\{\gamma\surr\bar B(u,\eps(1-2\eta_n)),\ \text{not}\ \gamma\surr\bar B(u,\eps(1+2\eta_n))\bigr\}\dd u.
\end{multline*}
By Lemma~\ref{lem:G} its expectation is at most \(C_f\,\E|\xi|\,r^2\nu_*\log\frac{1+2\eta_n}{1-2\eta_n}\le C\eta_n\), uniformly in \(\eps<r/8\).

\emph{Step 4: the whole-plane side.} Let \(\chi\in C_c^\infty(B(0,r))\) equal one on \(B(0,7r/8)\). Since \(\int g=0\) and \(\supp g\subset B(0,3r/4)\), \(\E|\langle S^\C(\eps),g\rangle-\langle h^\C,g\rangle|\le\E\|\chi(\tilde S^\eps-\tilde h)\|_{H^{-2}}\sup_{E_n}\|g\|_{H^2}\to0\) as \(\eps\to0\), by the remark at the end of Section~\ref{sec:fk}. Also \(\E|\langle h^\C,g-f\rangle|\le\E\|\chi\tilde h\|_{H^{-2}}\,C_f\eta_n\).

\emph{Step 5: the domain side.} The field of \cite[(1.2)]{MWW15} satisfies
\[
 \langle S^D(\eps),f\rangle=\langle h^D_\eps,f\rangle+m\int f(z)\,\E N^D_z(\eps)\dd z,
\]
where \(N^D_z(\eps)\) is the number of loops surrounding \(B(z,\eps)\), and \(\langle h^D_\eps,f\rangle\to\langle h^D,f\rangle\) in \(L^2\) (step~3 of the proof of Theorem~\ref{thm:perc}, which uses only \cite[Theorem~4.1]{MWW15}). Put \(F(x)=\E N^\Dd_0(e^{-x})\), a nondecreasing function.
\begin{itemize}
 \item \cite[Lemma~2.7]{MWW15} with \(j=1\) gives \(\E N^D_z(\eps)=F(\log(\mathrm{CR}(z;D)/\eps))+O((\eps/\mathrm{CR}(z;D))^\alpha)\), where \(\mathrm{CR}\) is the conformal radius.
 \item \cite[Lemma~2.6]{MWW15} gives \(F(x-\log(1-t))-F(x)\le Ct+Ce^{-\alpha x}\) for \(0\le t<1/2\) and \(x\) large.
 \item By the Koebe distortion theorem, \(|\log\mathrm{CR}(z;D_n)-\log\mathrm{CR}(0;D_n)|\le Cr/M_n\) for \(z\in B(0,r/2)\).
\end{itemize}
Since \(\int f=0\), \(|\int f(z)\E N^{D_n}_z(\eps)\dd z|\le\|f\|_1(Cr/M_n+C(\eps/M_n)^\alpha)\), so its \(\limsup\) as \(\eps\to0\) is at most \(C\|f\|_1r/M_n\).

\emph{Step 6: conclusion.} Combine Steps~3--5 on \(E_n\) and let \(\eps\to0\):
\[
 \bigl|\E\Phi(\langle h^{D_n},f\rangle)-\E\Phi(\langle h^\C,f\rangle)\bigr|\le2\|\Phi\|_\infty C(r/M_n)^\alpha+\mathrm{Lip}(\Phi)\,C\bigl(\eta_n+|m|r/M_n\bigr)\to0.\qedhere
\]
\end{proof}

No renewal theorem is used: only the one-sided Lipschitz bound of \cite[Lemma~2.6]{MWW15} enters, against a mean-zero test function. In particular the identification holds for weights of nonzero mean, for which the centring of \cite{MWW15} contributes the term \(m\int f\,\E N^D_z(\eps)\), which vanishes in the limit by Step~5.

\section{Remarks and open cases}\label{sec:remarks}

\emph{Where the hypotheses enter.} The model-specific inputs are of three kinds.
\begin{itemize}
 \item \emph{Decorrelation.} The far pairs in Lemma~\ref{lem:V-fk} use ratio mixing \cite[Proposition~2.9]{DM22}; for percolation, independence. This is the only place where spatial decorrelation is used, and it is used at one scale at a time.
 \item \emph{Counts and arms.} The crossing tail and the local counts \cite[Lemma~A.1, Corollary~A.2]{Pei26}, the one-arm bound \cite[(2.4)]{DM22}, or BK and RSW for percolation, enter Lemmas~\ref{lem:V-fk}--\ref{lem:W} and the uniform moments in Lemmas~\ref{lem:C-perc} and~\ref{lem:C-fk}.
 \item \emph{Loop convergence.} Hypothesis~(H), or the construction of Camia and Newman, enters only at a fixed macroscopic cut-off \(\eps\), in Lemmas~\ref{lem:C-perc} and~\ref{lem:C-fk}, and, for the random-cluster model, through the continuum properties of Lemma~\ref{lem:P}.
\end{itemize}
The argument excludes models in which the small loops are correlated with the macroscopic geometry at all scales. For instance, if the density of tiny loops depended on the type of the enclosing macroscopic cluster, then tiles inside one macroscopic cluster would stay correlated at every distance, and the far-pair bound of Lemma~\ref{lem:V-fk} would fail.

\emph{Jordan domains.} Theorem~\ref{thm:perc} is stated for the unit disc because \cite[Theorem~5]{CN06} is. Everything in Sections~\ref{sec:variance}, \ref{sec:swap} and~\ref{sec:perc-proof} is local and works in any Jordan domain \(D\), with test functions supported in compact subsets of \(D\) and (P-K4) using an RSW chain to \(\partial D\). The missing input is the analogue of \cite[Theorem~5]{CN06}, both parts, in \(D\); its proof uses statement (S), which holds for Jordan domains, and RSW. Lemma~\ref{lem:arms} also uses the boundary bound (10) of \cite{CN06} for the initial domain, whose proof uses the convexity of the disc (p.~26); a Jordan initial domain needs a three-arm bound near its boundary, uniform in the boundary point. Later domains are covered by the argument of Lemma~\ref{lem:arms}.

\emph{The FK-Ising model in domains.} For \(q=2\), Kemppainen and Smirnov prove convergence of the full wired loop ensemble with its exploration tree in domains \cite[Theorem~1.1]{KS}, in a Hausdorff metric on sets of loops. Ratio mixing holds in domains, for any graph and boundary condition \cite[Proposition~2.9]{DM22}, so Lemmas~\ref{lem:V-fk} and~\ref{lem:W} apply to test functions supported in compact subsets of the domain. What is missing is a matching of loops: for instance, that two distinct macroscopic lattice loops are not uniformly close, with high probability uniformly in the mesh, or labelled convergence through the exploration tree.

\emph{Other values of \(q\) in fixed domains, and \(q=4\).} For \(q\ne2\) we are not aware of a convergence statement for the nested loop ensemble in a fixed domain; this is the missing input for a domain version of Theorem~\ref{thm:fk}. At \(q=4\), the crossing tail and ratio mixing still hold \cite{DM22,Pei26}, so the argument of Section~\ref{sec:fk} reduces the case \(q=4\) to the convergence of the complete loop collection at \(q=4\).

\emph{Another route for percolation.} Lemma~\ref{lem:M} could also be approached from the Hausdorff convergence of \cite[Theorem~1]{CN06}, together with a lemma excluding two distinct macroscopic lattice loops that are uniformly close to each other, which would rest on arm-exponent bounds in the bulk and near the boundary. We have not pursued this.

\end{document}